\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,calc}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[1]
\newcommand{\F}{\mathbb F}\DeclareMathOperator{\rank}{rank}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\hypersetup{pdftitle={Square-Root Bounds and Small Exact Values for Minimal Obstructions to Common Linear Recovery on Three-Connected Binary Direction Systems},pdfauthor={Chunqing Liu and Chuyu Liu},pdfkeywords={Common linear recovery; common realization; minimal obstruction; binary matroids; relabeling; mixed witnesses}}

\title{Square-Root Bounds and Small Exact Values for Minimal Obstructions to Common Linear Recovery on Three-Connected Binary Direction Systems}

\author{Chunqing Liu \and Chuyu Liu}\date{}
\begin{document}\maketitle
\begin{abstract}
Consider a single simple three-connected binary direction matroid with \(r\) possible bijective labelings. Every proper nonempty subset of the labelings is to admit a common depth-two linear recovery rule of sharp cost five, but no signed depth-two rule is to work for the entire family. We also require the simultaneous labeled triangle relations to form a core. We prove that its minimum number \(m(r)\) of directions satisfies \(\max\{6,2+\lceil\sqrt{2r+2}\rceil\}\le m(r)<\tfrac32(\sqrt6+\sqrt2)\sqrt r+32\) for every integer \(r\ge3\). The upper bound holds even with triangle connectivity and exact linear depth three. The first four values are \(6,8,9,9\), and \(\limsup m(r)/\sqrt r\ge\sqrt{8/3}\). The lower bound counts dimensions lost in batches of triangles and, in the punctured-projective case, vanished matching edges. The upper bound uses a genuine three-color direction geometry with grouped exceptional markings and signed certificates on physical sum points. The constructed families admit sharp five-Lipschitz blind nonlinear depth-two recovery.
\end{abstract}
\noindent\textbf{Keywords:} common linear recovery; common realization; minimal obstruction; binary matroids; relabeling; mixed witnesses.
\textbf{2020 Mathematics Subject Classification:} Primary 05B35; Secondary 05D40, 41A65.

\section{One direction set, many markings}

If the physical directions \(a,b,c\) satisfy \(a+b=c\), three line averages and one plane average recover the value at the origin. This is the two-element-field case of finite-plane incidence inversion; compare \cite[Sec.~II-B, (11)--(13)]{DV}. When the directions are presented under several possible labelings, the triangle may move. A different triangle for each labeling does not give one decoder. We ask an extremal question: how many directions suffice to make \emph{every proper collection} of \(r\) labelings share an optimal linear rule, but the entire collection share none?

Fix a finite vector space \(G\) over \(\F_2\), distinct nonzero spanning directions \(D\subset G\), a label set \(L\) of size \(N=|D|\), and distinct bijections \(v_t:L\to D\), \(t\in[r]\). For each nonempty ordered word \(w=(i_1,\ldots,i_j)\), the observation on an arbitrary real function is

\begin{equation}\label{reading}
 A_w^t f=2^{-j}\sum_{J\subseteq[j]} f\left(\sum_{h\in J}v_t(i_h)\right).
\end{equation}
Repeated letters are allowed; the empty word is not. A common linear rule at depth \(k\) is a single coefficient vector \(\gamma\) with \(\sum_{1\le|w|\le k}\gamma_w A_w^tf=f(0)\) for all true markings in the specified subfamily and all \(f\). Its cost is \(\sum|\gamma_w|\). A blind decoder, not necessarily linear, takes the same raw observations with no marking identifier. A triangle in table \(t\) is a three-element label set whose directions sum to zero.

\begin{definition}[Extremal function]\label{def}
For \(r\ge3\), write \(m(r)=m^{\rm core}_5(r)\) for the least \(N\) such that: (i) every nonempty proper subfamily has a common depth-two rule of cost five; (ii) the whole family has no common depth-two linear rule, of any cost; (iii) the simple binary matroid represented by \(D\) is three-connected; (iv) every function \(h:L\to L\) taking each triangle of each table to a triangle of that \emph{same} table is bijective. Condition (iv) is the core condition on the whole marked structure, not rigidity of each individual table. For finite relational cores see \cite[Sec.~2]{Bod}.

\end{definition}
The notation \(m^+(r)\) denotes the least size subject in addition to connectedness of the physical triangle adjacency graph and common linear depth exactly three. Hence \(m(r)\le m^+(r)\).

\begin{theorem}\label{main}
For every integer \(r\ge3\),
\[
 \max\{6,2+\lceil\sqrt{2r+2}\rceil\}
 \le m(r)\le m^+(r)<\tfrac32(\sqrt6+\sqrt2)\sqrt r+32 .
\]
In particular both minima have order \(\sqrt r\), with
\[
 \sqrt2\le\liminf_{r\to\infty}\frac{m(r)}{\sqrt r},\quad
 \sqrt{8/3}\le\limsup_{r\to\infty}\frac{m(r)}{\sqrt r}
 \le\limsup_{r\to\infty}\frac{m^+(r)}{\sqrt r}
 \le\tfrac32(\sqrt6+\sqrt2).
\]
The two minima agree for \(r=3,4,5,6\), taking values \(6,8,9,9\), respectively. The construction at \(r=3h^2\), powers of two \(h\ge8\), has \(N=9h\), giving \(\liminf m^+(r)/\sqrt r\le3\sqrt3\).
\end{theorem}
The lower estimate comes from affine independence, but the upper estimate requires a realization of order \(N^2\) constraints on one set of \(N\) directions. A witness supported on one common triangle cannot do this. Instead we arrange that the moving sums of three pairs have a fixed \emph{distribution} on the same three output labels under each retained marking. Their cancellation after the missing marking is restored must be ruled out for signed, not only for positive, coefficients. This is why our proof keeps the actual exterior sum points.

The single-system optimal noise bound and the two-system cost-five test are prior results \cite[Sec.~1.1]{LL1}, \cite[Lem.~4.2 and Thm.~4.3]{LL2}. Label restriction \cite[Thm.~7.2]{LL3} is different from deletion of a marking: every surviving marking here retains every label. Arbitrarily large deletion-minimal conflicts and the median argument are known on short-circuit-connected systems \cite[Thm.~1.1 and Sec.~6]{LL4}; those examples have a two-separation. Three-connected rigid families for universal relabeling and transposition tests are known \cite[Thm.~D and Sec.~9]{LL5}, but bounded-size subfamily tests do not impose deletion minimality. Neither result gives the extremal order in Theorem~\ref{main}. In general, rank bounds for minimally infeasible subsystems are classical; see, for instance, \cite[Thm.~2.1 and Lem.~2.3]{CDZ}. Our lower bound uses the supports and terminal rows specific to \eqref{reading}; our upper bound must realize the constraints by actual binary sums.

An analogous private-violation idea is known in constraint-satisfaction nonredundancy (see \cite[Proposition 17]{BCK}). Here the witness is a probability on actual pairs, its output distribution must agree, and signed obstruction has to hold on the physical sum fibers; an abstract nonredundancy construction alone gives none of these geometric properties.
\section{Probability witnesses and dimension bounds}

Merge reversed words and use \(A_{aa}=A_a\), without increasing cost. Put \(M=\binom N2\); the coefficient of \(A_{ab}\) is \(-2q_{ab}\) for \(a\ne b\), and that of \(A_a\) is \(z_a+\sum_{b\ne a}q_{ab}\). For a marking \(t\) the linear map \(E_t\) sums edge weights by their physical exterior sum \(x\notin D\cup\{0\}\); \(P_t\) sums them by the label of their physical sum when internal. Coordinates are indexed by unordered distinct pairs.

\begin{lemma}\label{prob}
The equations for a common rule are precisely

\begin{equation}\label{eq}
 \boldsymbol1^\top q=1,\qquad E_tq=0,\qquad z=P_tq\quad(t\text{ selected}).
\end{equation}
A cost-five rule exists exactly when these equations admit \(q\ge0\).

\end{lemma}
\begin{proof}
Expand the coefficients of the point values in \eqref{reading}. At exterior points they are \(-E_tq/2\); at the directions they are \((z-P_tq)/2\) in label order. At zero the coefficient is \((\sum z+\sum q)/2\), and the other equations give \(\sum z=\sum q\). Conversely, testing a formula on \(1,\delta_0\) shows that the total singleton and pair coefficients equal \(3,-2\): they solve \(C_1+C_2=1,\ C_1/2+C_2/4=1\). Thus no depth-one formula exists. Cost five requires all pair coefficients to be nonpositive; if \(q\ge0\) solves \eqref{eq}, all singleton coefficients are nonnegative as well.

\end{proof}
Thus a positive edge in an optimal witness must be internal in every retained marking, and its \emph{aggregate} terminal-label law, not its own terminal, must be preserved. For \(T\ne\varnothing\), let \(I_T\) denote the common internal pairs. Restrict all columns to \(I_T\) and stack the differences \(P_t-P_{t_0}\), \(t\in T\), in a matrix \(B_T\), where \(t_0\in T\).

\begin{proposition}\label{lower}
For an obstruction of Definition~\ref{def}, let \(s_D=|(D+D)\setminus(D\cup\{0\})|\). Then

\begin{align}
 r-|T|&\le |I_T|-\rank_{\mathbb R}B_T,\label{support}\\
 r&\le\min\left\{M-s_D-1,\ M-\lceil N/2\rceil+1\right\}.\label{simple}
\end{align}
In particular \(m(r)\ge\lceil1+\sqrt{2r-1}\rceil\).

\end{proposition}
\begin{proof}
Choose a normalized probability witness \(h_j=(q^j,z^j)\) for each omission. The \(h_j\) are affinely independent: a row of system \(j\) with nonzero residual on \(h_j\) vanishes on the others, so applying it to an affine dependence kills its \(j\)th coefficient. Normalization makes the vectors linearly independent as well. For \(j\notin T\), positivity puts \(q^j\) in \(\mathbb R^{I_T}\), and \(z^j=P_{t_0}q^j\) makes projection to \(q\) injective on their span. These vectors belong to \(\ker B_T\), proving \eqref{support}.

A single system has affine solution dimension \(M-s_D-1\): its nonempty exterior rows have disjoint supports and at least one internal pair exists. Take a triangle of some marking \(u\); it fails in some \(v\), else it supplies a common formula. In the affine solution set for \(u\), the three point masses on the edges of this triangle give the three coordinate vectors in the residual \((z-P_vq)\) restricted to the three vertices. Indeed in \(v\) none of their sums is any of these three directions. The origin in this residual space is also attained since the two systems form a proper subfamily. Thus \(v\) cuts dimension by at least three. Their common affine space contains \(r-2\) affinely independent witnesses, proving \(r\le M-s_D-1\).

If \(D\cup\{0\}\) is closed under addition, uniform pair weights have uniform terminal law for every marking: each direction has \((N-1)/2\) representations. Otherwise fix \(a,b\in D\) with \(c=a+b\) exterior. For each \(d\notin\{a,b\}\) in \(D\), use \(\{a,d\}\) or \(\{b,d\}\) if either has exterior sum. Failing this, use \(\{a+d,b+d\}\), an exterior pair of sum \(c\) with at most two preimages \(d,d+c\). The latter pairs are distinct from the former and from \(\{a,b\}\): a pair with sum \(c\) containing \(a\) or \(b\) must be \(\{a,b\}\), which would require \(d=0,c\). Thus there are at least \(1+\lceil(N-2)/2\rceil\) exterior pairs. Apply \eqref{support} to a singleton and solve the quadratic inequality.

\end{proof}
A useful contrast is the case in which every deleted subfamily shares one triangle. Let \(\tau_j\in\F_2^L\) be the incidence vector of such a triangle on omitting \(j\). The binary matrix of marking \(j\) kills all \(\tau_i,\ i\ne j\), but not \(\tau_j\); otherwise the triangle would serve all markings. Thus the \(\tau_i\) are independent. If \(d=\dim G\), then \(r-1\le N-d\); since \(N\le2^d-1\), this forces \(N\ge r-1+\lceil\log_2r\rceil\). The square-root construction must therefore use genuinely mixed witnesses. Appendix~\ref{rectangle} also shows why two independent single swaps do not suffice.

\section{Loss of dimensions in batches of triangles}\label{sec:loss}
Put \(E=3T\), where \(T\) is the number of physical triangles. Thus \(E\) is the number of internal distinct unordered pairs in any table. The number \(E\) is fixed, whereas the sets of internal labeled pairs can change. Define the total excess loss
\[
 G_0=E-(r-1).
\]
For a nonempty family \(S\), let \(W(S)\) be the real span of the normalized nonnegative witnesses of Lemma~\ref{prob}, interpreted as the zero space if none exist. Beginning with one table, add tables in any order. The initial dimension is \(E\); the final one is zero. The dimension drops by \(d=1+g\), with \(g\ge0\), at each step: the witness omitting the newly added table has a nonzero residual in at least one of its constraints. The sum of the \(g\)'s is \(G_0\).

Assign each triangle of a base table to the step in which it first ceases to be a common triangle. The batches partition its triangles, and hence their edges, since each internal pair is in exactly one triangle. Every edge in a previously common triangle gives a unit vector in the old witness space. For the batch at a step, let \(u\) be the number of its labels and \(K\) the number of its edges. The output difference on an edge sends its old output \(x\) to \(\mathbf e_x-\mathbf e_y\), with all exterior outputs provisionally merged as a symbol \(*\). No edge of this batch has unchanged output. The rank of this map on the batch columns is at most \(d\), and is at least three for any nonempty batch: restricting the three edges of a disappearing triangle to its original three coordinates gives a permutation matrix. Moreover the columns are edge differences in a graph covering the \(u\) old labels with no loops, so their rank is at least \(u/2\). In particular \(d-1\ge\max\{3,u/2\}-1\ge u/3\). If \(\ell\) labels participate in physical triangles, we obtain
\begin{equation}\label{ell}
 G_0\ge \max\{2,\lceil\ell/3\rceil\}.
\end{equation}

\paragraph{A sharper batch bound.}
Project the residuals just described onto the original \(u\) label coordinates. Some columns become \(\mathbf e_x\) (call \(x\) an anchor); the others are nonzero differences \(\mathbf e_x-\mathbf e_y\). Every label occurs as an old output. The projected rank \(\rho\) is \(u\) minus the number of unanchored connected components, each of which has at least two vertices. Thus \(u\le2\rho\), and \(\rho\ge3\) for nonempty batches. If an unanchored component has two labels \(x,y\), the pair \(xy\) cannot be an edge of the batch: the edge \(yz\) of an old triangle \(xyz\) would have to output \(y\) instead of \(x\), an impossibility. If \(u=2\rho\), all components are such pairs, and \(K\le\binom{2\rho}2-\rho\). If \(u\le2\rho-1\), the complete graph bound gives the same inequality \(K\le2\rho(\rho-1)\). Since \(\rho\le g+1\), this yields \(K\le2g(g+1)\).

Choose the second table to have a different set of internal pairs from the base table. Such a choice exists: if the sets agree in all tables, the uniform probability on that set has the same output distribution, because each output label occurs half as often as its degree in the internal-pair graph. Let \(m\) base internal edges become exterior at this first step. We have \(m\ge2\), as both graphs have even degrees and the same size; their symmetric difference cannot consist of just two distinct edges. The \(m\) coordinates must vanish in the new nonnegative witness space. On all other changed internal edges the output difference has rank at least \((u-m)/2\); the two restrictions use disjoint old columns. Thus \(g+1\ge m+(u-m)/2\), giving \(u\le2g\). The batch triangle-edge graph has even degrees, so for \(u=2g\) it must omit at least \(g\) edges of the complete graph. For \(u<2g\) the complete graph estimate suffices. In both cases \(K\le2g(g-1)\). Write \(a\ge2\) for the initial excess and \(b=G_0-a\) for the rest. Summing gives
\begin{equation}\label{batchquad}
 E\le2a(a-1)+2b(b+1)\le2G_0(G_0-1).
\end{equation}

\subsection{Binary triangle capacity}\label{sec:capacity}
For \(n+1=Q+s\), where \(Q\) is the largest power of two at most \(n+1\) and \(0\le s<Q\), set
\[
 B(n)=\binom{Q-1}2+3\binom{s}2=\binom n2-s(Q-s).
\]
This classical number is the maximum of \(3T\) among all \(n\)-point sets of distinct nonzero binary vectors (ambient rank unrestricted); see \cite[Theorem 1]{CH}, \cite[Theorems 1--2]{Chen} and \cite[Theorem 1.5]{SS}. We recall a proof to specify exactly the capacity used below. For \(A=D\cup\{0\}\), let \(\tau(A)\) count ordered triples summing to zero in \(A\). Then \(\tau(A)=1+3n+6T\). Order vectors by their binary coordinates. Compress the two-element cosets of \(\langle p\rangle\), \(p\ne0\), toward the smaller representative when exactly one vector is present. The smaller representatives form the linear complement in which the leading nonzero bit of \(p\) is zero. Fix a triple of cosets summing to zero. An empty coset contributes nothing; a full one makes the count independent of the chosen representatives in the other two; three singletons become a zero-sum triple after compression. This remains true for repeated cosets. Hence compression does not decrease \(\tau\). Every actual move reduces the sum of the binary integers; if a lower point is missing while a larger one is present, compression along their sum moves at least one point. Thus a terminal set is the initial interval of length \(Q+s\), a subgroup of size \(Q\) and \(s\) points of a second coset. Its \(\tau\) is \(Q^2+3s^2\). This proves the formula and its attainment, without preserving connectivity or markings.

For even \(u,v\ge2\),
\begin{equation}\label{glue}
 B(u+v-2)\ge B(u)+B(v).
\end{equation}
Indeed an even-sized extremal set has an exterior pair (its internal graph has even degrees). Glue two extremal vector sets along a chosen exterior pair by identifying their two independent vectors and otherwise choosing independent basis elements. Their spans intersect only in the common plane; their sets meet exactly at the two chosen points, so no original triangle is lost or counted twice. In particular \(B(u+2)\ge B(u)+3\) for positive even \(u\). Also \(B\) is nondecreasing, by enlarging the ambient space.

For the first batch, let \(h\) be the number of old output labels of changed edges that remain internal. The first-step argument gave \(g+1\ge m+h/2\). Any batch triangle with a label outside these \(h\) labels uses at least one of the \(m\) exteriorized edges opposite that label; there are at most \(m\) such triangles. Hence
\[
 K\le3m+B(h)\le3m+B(2(g+1-m)).
\]
For \(2\le m\le g\), the right side decreases weakly with \(m\) by \eqref{glue}. If \(m=g+1\), then \(h=0\) and all changed edges exteriorize, giving \(K=m\le6+B(2g-2)\). Subsequent batches satisfy \(K\le B(2g+2)\) since \(u\le2(g+1)\). Combining the first-batch bound with subsequent ones by \eqref{glue}, including empty batches by monotonicity, proves
\begin{equation}\label{batchB}
 E\le6+B(2G_0-2).
\end{equation}

\begin{theorem}[Three-connected physical capacity]\label{physicalcap}
Let \(D\) be simple, three-connected, spanning, and not the full set of nonzero points. With \(N=|D|\) and \(N+1=Q+s\) as above, for \(Q\ge16\) the exact maximum of \(E\) is
\[
 F(N)=B(N)-\tfrac32(3-s)_+(Q-6).
\]
For each such size \(Q\ge16\), the maximum is attained by a triangle-connected set. For \(N=6,7,\ldots,14\) the respective maxima are \(12,0,12,21,30,39,51,66,84\).
\end{theorem}
\begin{proof}
For \(s\ge3\) the unrestricted bound suffices. For \(s=0,1,2\), let the ambient group have size \(L\ge2Q\) (full projective space excluded). Choose a hyperplane minimizing the number \(b\) of points outside it, so \(b\ge3\) by three-connectivity. If \(3\le b\le Q/2+s-3\), the hyperplane contains \(Q+s-b\) points of \(A=D\cup\{0\}\). Using binary capacity inside, and counting at most \(3b^2\) triples with two outside,
\[
 \tau(A)\le Q^2/4+3(Q/2+s-b)^2+3b^2
 =Q^2+3s^2-3(b-s)(Q-2b).
\]
The last product is concave in \(b\), equaling \((3-s)(Q-6)\) at both ends of the interval.

Otherwise \(b\ge Q/2+s-2\). Put \(M=N+1\) and \(a_\chi=\sum_{x\in A}\chi(x)\) for each character of the ambient group. Orthogonality gives \(\sum_\chi a_\chi^2=LM,\ \sum_\chi a_\chi^3=L\tau(A)\), and \(a_\chi\le M-2b\) for all nontrivial characters. Consequently
\begin{equation}\label{fouriercap}
 \binom N2-E=\tfrac12(M^2-\tau(A))\ge bM(1-M/L).
\end{equation}
For \(Q\ge16\), this is at least
\[
 \frac{(Q/2+s-2)(Q^2-s^2)}{2Q}
 \ge\frac{Q(Q-4)}4
 \ge s(Q-s)+\tfrac32(3-s)(Q-6).
\]
The two inequalities follow by substitution of \(s=0,1,2\) and \(Q\ge16\).

For attainment, use a subgroup \(H\) of size \(Q\) and a point \(p\notin H\). If \(s\ge3\), use \(A=H\) plus any \(s\) points of \(p+H\). If \(s<3\), choose independent \(e_1,e_2,e_3\in H\), let \(X\) be \(3-s\) of these three, and set
\[
 A=(H\setminus X)\cup\{p,p+e_1+e_2,p+e_1+e_3\}.
\]
The deleted set has no zero-sum triple and all sums of two outside points lie in \(H\setminus X\). Inclusion-exclusion gives \(\tau(A)=Q^2-3Q|X|+3|X|^2+27\), as required.

Here the internal nonzero points number at least \(Q-4\); deleting any one leaves a spanning set in \(H\). A separation within their matroid would bound their size by \((Q/2-1)+(2^2-1)=Q/2+2<Q-4\): both side ranks are at least two and sum to at most \(\dim H+1\). In the full set, a cut with at least two internal points on each side inherits this rank bound. If one side has at most one internal point, the other spans \(H\); either that other side contains an outside point and spans everything, or the small-internal side has at least three distinct outside points, which are independent and meet \(H\) in dimension at least two. Singleton cuts also have the required rank. For any internal \(x,y\), choose \(z\) with \(z,z+x,z+y\) internal: at most twelve choices are forbidden. Thus the triangle adjacency graph on internal points is connected; outside points connect via pair sums. This proves both connectivities.

The rank classifications in Appendix~\ref{app:small} prove the small capacities at \(6,7,8\). At \(N=9\) (\(Q=8,s=2\)), the hyperplane argument gives at least fifteen exterior pairs for \(b=3\), and \eqref{fouriercap} gives at least fifteen for \(b\ge4\); the nine-point set in Section~\ref{sec:nine} attains twenty-one internal pairs. For \(10\le N\le14\), the full seven nonzero vectors in \(H=\mathbb F_2^3\) with at least three outside points attain \(B(N)\). The seven-point subset is three-connected since two subspaces of rank at most two cover at most six points, and the preceding extension argument works verbatim.
\end{proof}

Theorem~\ref{physicalcap} concerns only the geometry of one physical set; it does not assert attainment by a family of markings. Combining it with \eqref{batchB} yields the necessary dyadic bound
\begin{equation}\label{dyadic}
 r\le F(N)-\lceil N/2\rceil+\mathbf1_{s\le2}.
\end{equation}
In fact set \(g_*=\lceil N/2\rceil+1-\mathbf1_{s\le2}\). Apart from the impossible \(N=7\), \(F(N)-B(2g_*-4)\ge9\): for \(s=0,1,2\) and \(Q\ge16\) the differences are \(9,3Q/2,9\); for odd \(s\ge3\) and even \(s\ge4\) they are \(3(2s-3),3(s-1)\). Direct substitution covers \(N=6,8,9\). If \(G_0\ge g_*\) use \(r=E+1-G_0\); otherwise use \eqref{batchB}, since \(B(2G_0-2)-G_0\) increases with integer \(G_0\ge2\). This proves \eqref{dyadic}. The function \(F\) need not increase across dyadic boundaries; the inequality should be tested on each candidate size, not inverted assuming monotonicity.

\subsection{The missing-point exception}\label{sec:missing}
Suppose \(D=V\setminus\{0,p\}\), with \(p\ne0\) and \(N=2k,\ k\ge7\). Here the external pairs form a perfect matching in each table and \(E=2k(k-1)\). We prove the stronger loss bound \(G_0\ge2k\). No core or triangle connectivity is needed for this step. A common exterior pair \(x\bar x\) of a subfamily supplies the unnormalized witness
\(\sigma_x=\sum_{j\ne x,\bar x}\mathbf e_{\{x,j\}}\): each table sends those edges bijectively onto the other \(N-2\) output labels. Hence the full family has no common exterior pair.

At a step adding table \(C\), let \(t\) old common exterior pairs be lost. Throughout the chain \(\sum t=k\). Among their \(2t\) endpoints, let \(b\) new matching edges have both endpoints there. Write \(W,W'\) for the old and new witness spans. Projection \(\pi\) to the new matching coordinates has rank at least \(2t-b\) on \(W\), since each star \(\sigma_x\) contributes the corresponding coordinate. For a new matching edge \(xy\) with both endpoints among those \(2t\), \(\sigma_x-\sigma_y\) is in its kernel. Write \(X,Y\) for the original matched pairs of \(x,y\), and \(u_X\) for the output of \(x\bar x\) in \(C\); the old pair has now become internal. With the original table \(A\) as base,
\[
 (P_A-P_C)\sigma_x=\mathbf e_y-\mathbf e_{\bar x}+\mathbf e_{u_X}.
\]
Project output labels of the \(2t\) endpoints to their respective old pair coordinates, the others to zero, by \(J\). Let \(P\mathbf e_X=J\mathbf e_{u_X}\). The induced matrix has column norm at most one, so \(2I-P\) is invertible, and
\(J(P_A-P_C)(\sigma_x-\sigma_y)=(2I-P)(\mathbf e_Y-\mathbf e_X)\).
The \(b\) edges between old pairs form a loopless multigraph of maximum degree two, allowing parallel two-cycles. Its incidence rank is at least \(b-\lfloor t/2\rfloor\). Since \(W'\) is in both kernels,
\[
 d\ge2t-b+b-\lfloor t/2\rfloor=\lceil3t/2\rceil,\qquad g\ge t
\]
(the latter is automatic for \(t=0\)). Set \(a=g-t\ge0\).

For the batch of disappearing triangles at that step, let \(K\) be its edge count, \(m\) its now exterior edges, and \(\rho\) the residual rank on the remaining internal changed edges. Their unit vectors lie in \(W\cap\ker\pi\), whereas the \(m\) exteriorized coordinates and the stars show \(\rank(\pi|_W)\ge\max\{m,t\}\). Thus
\[
 d=t+a+1\ge\max\{m,t\}+\rho,\quad
 \rho\le a+1,\quad m\le t+a+1-\rho .
\]
If \(K>0\), any disappearing triangle has at most one exteriorized edge, so \(\rho\ge2\) and \(a\ge1\). As in the batch argument, there are at most \(2\rho\) old outputs of the remaining changed edges. At most \(m\) triangles have a point outside these outputs. By \eqref{glue} and the even-degree bound,
\[
 K\le3m+B(2\rho)\le3t+B(2a+2)\le3t+2a(a+1).
\]
The same inequality holds for empty batches. Write \(A_*=\sum a=G_0-k\). Summing gives
\begin{equation}\label{matchsum}
 E=2k(k-1)\le3k+\sum B(2a+2)\le3k+2\sum a(a+1).
\end{equation}
If \(A_*\le k-2\), the last expression is at most \(3k+2(k-2)(k-1)<E\). If \(A_*=k-1\) with at least two positive \(a\)'s, the squared sum is at most \((k-2)^2+1\), giving at most \(E-k+8\), impossible when \(k\ge9\). Since \(2k+2\) is a power of two, only \(k=7\) remains: if all \(a\le4\) their squared sum is at most \(20\), giving at most \(73<84\); for the split \(5+1\), the middle expression is \(21+B(12)+B(4)=75<84\).

If \(A_*=k-1\), therefore just one step has positive \(a\). Choose the second table with matching different from the first. The first batch is nonempty and every nonempty batch has positive \(a\), so these two tables share no triangle. Let \(t\) now be their number of lost matching pairs. The graph connecting the outputs of their common internal edges is loopless; denote its incidence rank by \(\delta\). Independent exterior coordinates and residuals give \(d\ge t+\delta\). Any two-point component \(xy\) must be an exterior pair in both tables: otherwise a triangle \(xyz\) in one table has at least one of \(xz,yz\) still internal in the other, and its output cannot stay unchanged or switch to an endpoint of that edge. An isolated point loses all its \(k-1\) old output edges to the new matching, so there is at most one isolate. If \(\delta\le k\) and no isolate, all components are pairs, giving identical matchings. If one isolate and \(\delta\le k\), the rest is a triple and \(k-2\) pairs, implying \(t\le2\), but the isolate gives \(t\ge k-1\). Both impossible. Thus \(\delta\ge k+1\) and the first step has \(a=d-1-t\ge k\), contradicting \(A_*=k-1\). This proves \(G_0\ge N\).

\subsection{The universal integer lower bound}
For the missing-point case we have already obtained
\[
 r=E+1-G_0\le \binom N2-3N/2+1.
\]
For all other geometries with \(N\ge9\), put \(U=\binom N2-(N-1)\). We first show \(E\le U\). For \(3\le s\le Q-2\) use \(s(Q-s)-(N-1)=(s-1)(Q-s-2)\ge0\). For \(s\le2\) apply Theorem~\ref{physicalcap}: the three losses at \(Q\ge16\) are \(9Q/2-27,4Q-19,7Q/2-13\), and \(N=9\) is already covered. For \(s=Q-1\), our non-exceptional hypothesis and the exclusion of a full projective set force ambient size \(L\ge4Q\); since \(b\ge3\), \eqref{fouriercap} gives a loss greater than \(3(N+1)/2\). Thus \(E\le U\).

Let \(c_0=\lceil N/2\rceil\). If \(G_0\ge c_0+1\), then \(r\le U-c_0\). If \(G_0\le c_0\), \eqref{batchB} and monotonicity give \(r\le7+B(2c_0-2)-c_0\le U-c_0\). Indeed \(U-B(2c_0-2)\ge7\): for even \(N\ge10\) it is at least \(N-2\); for odd \(N\ge15\) the even-degree bound gives at least \((N-1)/2\); for \(N=9,11,13\) it is \(7,15,15\). For \(N\le8\), the exclusions in Appendix~\ref{app:small} yield the same bound. Therefore
\begin{equation}\label{ultimate-lower}
 r\le\binom N2-\lceil3N/2\rceil+1,\qquad N\ge2+\lceil\sqrt{2r+2}\rceil .
\end{equation}
The integer equivalence follows from \(2r+2\le(N-2)^2\), respecting its parity. The lower floor six follows from simple/cosimple rank as in Appendix~\ref{app:small}.

There is also a genuine dyadic effect on an upper limit. For powers \(Q\to\infty\), take \(s=\lfloor Q/3\rfloor,\ N_Q=Q+s-1,\ r_Q=B(N_Q)\). No size \(N\le N_Q\) can realize \(r_Q\), since \(r\le E-1\le B(N_Q)-1\) by \eqref{ell}. Now \(B(N_Q)/Q^2\to2/3\) and \((N_Q+1)/Q\to4/3\). Thus
\begin{equation}\label{limsup-lower}
 \limsup_{r\to\infty}\frac{m(r)}{\sqrt r}\ge\sqrt{8/3}.
\end{equation}
This is a bound for the upper limit, not for every sufficiently large integer \(r\).
\section{Three colors and grouped exceptional markings}\label{sec:group}
Let \(\mathcal B\) be a set of \(p\) distinct nonzero vectors spanning a binary macro-space, partitioned into three classes \(X,Y,Z\), each of size at least four. A macro-edge \(uv\) is valid if \(u\ne v\) and \(u+v\in\mathcal B\). Suppose each class contains two specified vertices joined by valid edges to all vertices of the other classes. Let \(R\) count the valid cross-class edges.

\begin{theorem}\label{thm:group}
For every integer \(r\) in
\[
 4p+2|X|+|Y|-18\le r\le R,
\]
there is a family satisfying the stronger definition \(m^+(r)\) on \(3p\) directions. Its common linear depth is exactly three and the cost at depth three is at most \(239/15\).
\end{theorem}
\begin{proof}
Choose a bijection \(\eta:\mathbb Z/3\to\mathbb F_2^2\setminus\{0\}\). For each \(u\in\mathcal B\) the three directions are \((u,\eta(c))\), \(c\in\mathbb Z/3\); their differences span the hidden space, and the macro-coordinates span by hypothesis. Label these directions \(u^c\). The marking \(t\) sends \(u^c\) to \((u,\eta(c+s_t(u)))\). Orient cross-class edges using \(X<Y<Z\). For each type \(UV\) and source \(i\), partition its valid targets into groups \(J\); edges touching any specified vertex must be singleton groups. Make one table per group:
\begin{center}
\begin{tabular}{ll}
\toprule
Table & Nonzero phases \(s_t\)\\
\midrule
\(XY(i,J)\)& \(-1\) on \(X\setminus\{i\}\) and on \(J\subset Y\)\\
\(XZ(i,J)\)& \(-1\) at \(i\in X\), \(+1\) on \(J\subset Z\)\\
\(YZ(i,J)\)& \(+1\) at \(i\in Y\), \(+1\) on \(Z\setminus J\)\\
\bottomrule
\end{tabular}
\end{center}
For \(UV\), the \(2|U|+2|V|-4\) specified incident edges are singles, and any remaining targets need at most \(|U|-2\) groups altogether. Thus the minimum permitted number is at most \(4p+2|X|+|Y|-18\le6p\). Successive splits of groups realize all sizes from that minimum to \(R\).

Write \(\Delta_t(u,v)=s_t(u)-s_t(v)\) in the cyclic color group. For a valid cross-class edge of the indicated type, the differences in its own type's table are
\[
 -\mathbf1_{u\ne i}+\mathbf1_{v\in J},\quad
 -\mathbf1_{u=i}-\mathbf1_{v\in J},\quad
 \mathbf1_{u=i}-\mathbf1_{v\notin J}
\]
respectively. In other types the difference is zero or \(-1\). Therefore \(+1\) occurs exactly in the table assigned to this edge. Every table is distinct, since it has at least one such edge. If that table is omitted, uniformly weight the three pairs \(u^c,v^{c+1}\). Their colors differ in every retained table; their sums visit exactly the three labels of \(w=u+v\), in possibly varying order. Hence
\[
 \frac13\sum_{c\in\mathbb Z/3}
 (A_{u^c}+A_{v^c}+A_{w^c}-2A_{u^c v^{c+1}})
\]
is a common depth-two rule of sharp cost five by Lemma~\ref{prob}.

\paragraph{Core and connectivity.}
For every valid cross-class pair the events \(\Delta=0,-1\) each occur at least twice. For \(XY\), use \(XZ\) singletons with source different from, or equal to, the given \(X\) vertex and either specified \(Z\) target; for \(XZ\), use \(XY\) with source equal to, or different from, the \(X\) vertex and specified \(Y\) targets; for \(YZ\), use \(XZ\) with target different from, or equal to, the \(Z\) vertex and specified \(X\) sources. For same-class pairs both nonzero differences also occur at least twice: use \(XZ\) source choices for \(XX\), \(YZ\) sources for \(YY\), \(XZ\) targets for \(ZZ\), with specified opposite endpoints; zero occurs in multiple tables between the other classes. Thus the pairs lying in a triangle in every table except one are precisely the indicated pairs \(u^c,v^{c+1}\) on valid assigned cross-class edges. Same-block or invalid macro-pairs cannot be in a triangle at all. No pair is triangular in every table.

A map preserving all labeled triangles preserves the unique missing-table index for such a pair: its image is distinct and triangular in every retained table, and cannot be triangular in all. A specified-incident singleton table has only one assigned macro-edge. For each \(u\), take two specified neighbors in another class. The two corresponding pair conditions require the image of every label \(u^c\) to stay within its original block, by intersecting the two endpoint-block unions. Write its color map \(g_u\). On valid \(uv\) it satisfies \(g_v(c+1)=g_u(c)+1\). The complete tripartite incidence on the six specified blocks implies that all their color maps are the same cyclic translation, by comparing \(XY,XZ,YZ\). The other blocks connect to them, so also use this translation. Its three possibilities are precisely the whole-family endomorphisms.

For any two actual directions choose two specified blocks in a class different from their classes; in each choose a color different from both endpoint colors. This supplies two different common neighbors in the triangle adjacency graph. Thus the graph stays connected after deleting any point. In a separation with intersection of spans of dimension at most one, the minority-side point of each crossing triangle belongs to that intersection. It is therefore the same possible nonzero vector for every crossing triangle. Removing that point from the graph (retaining adjacencies between the other two points of each original triangle) leaves all remaining points on one side, a contradiction when both sides have at least two points. Triangle connectivity excludes a one-separation. This proves the required matroid three-connectivity.

\paragraph{Signed obstruction on the physical sum points.}
Fix a macro-point \(k\in\mathcal B\). The unordered macro-pairs of sum \(k\) form a partial matching \(M_k\), missing at least \(k\) itself. We seek rational weights \(\lambda_t(k)\) with total three, for which each edge of this matching has phase events \(0,\pm1\) of total weight one each. The weights are \emph{signed}. A table can be assigned at most one cross-class matching edge (all its assigned edges have one source). Preassign weight one to each such table, zero to the others; the \(+1\) events of all cross-class edges have thus been met. Deduct all these weights from the desired event totals. Let \(L_0\) be the remaining total weight, and \(r_e\) the remaining \(-1\) target for a cross-class edge. For same-class edges denote the two remaining nonzero targets, in the order specified below, by \(r_e,r'_e\). Only \emph{unoccupied singleton} tables will now receive added weights.

Let \(a,b,c\) be the matrices of additional weights on singleton \(XY,XZ,YZ\) tables respectively, with totals \(A,B,C\) summing to \(L_0\). Write the following margins and differences:
\[
\begin{array}{c|ccc}
 &F_i&S_i&D_i\\\hline
 X &\alpha_i=\sum_j a_{ij}&\beta_i=\sum_l b_{il}&u_i=\beta_i-\alpha_i\\
 Y &\alpha'_j=\sum_i a_{ij}&\gamma_j=\sum_l c_{jl}&v_j=\gamma_j-\alpha'_j\\
 Z &\gamma'_l=\sum_j c_{jl}&\beta'_l=\sum_i b_{il}&w_l=\beta'_l-\gamma'_l
\end{array}
\]
with \(\sum_Xu=B-A,\ \sum_Yv=C-A,\ \sum_Zw=B-C\).
The phase table gives the following equations on the cross-class matching edges:
\begin{align}
 A+u_i+v_j&=r_{ij} &&(XY),\label{marg1}\\
 L_0-B+u_i+w_l&=r_{il} &&(XZ),\\
 C-v_j+w_l&=r_{jl} &&(YZ).\label{marg3}
\end{align}
For example the first expands to \(A-\alpha_i-\alpha'_j+\beta_i+\gamma_j\), with the assigned singleton position necessarily unoccupied by additional weights. For a same-class edge \(ij\), the two nonzero phase totals are \(F_i+S_j,F_j+S_i\) in one of the two orders. Name the targets in this order. The equations are
\begin{equation}\label{marg-s}
 D_j-D_i=r_e-r'_e,\qquad F_i+F_j=r_e-D_j .
\end{equation}
After the total weight and these nonzero events are fixed, the zero-event condition is automatic.

Choose totals first. A class exhausted by same-class matching edges needs its two margins to sum to \(\sum_e(r_e+r'_e)\); this prescribes the one matrix total between the other classes. At most two such prescriptions exist because the matching has an unmatched vertex. Form the three-vertex multigraph of cross-class matching edges. Call a class free if it has an unmatched vertex or an internal matching edge, allowing its total difference to vary freely. A connected component with no free class can only consist of two classes paired completely to one another: a three-class component would use every vertex, and an isolated nonfree class is impossible. In that case neither class nor the remaining class is exhausted by internal matching edges. If the matched classes have size \(n\), summing \eqref{marg1}--\eqref{marg3} gives respectively
\[
 (n-3)A+L_0=\sum r_e,\quad
 (3-n)B+(n-1)L_0=\sum r_e,\quad
 (n-3)C+L_0=\sum r_e .
\]
The applicable equation is solvable because each class has at least four vertices. Choose remaining totals rationally with sum \(L_0\).

Make the difference equations on individual matching edges hold, which is possible independently on disjoint endpoints. An endpoint increment on a cross-class edge permits a corresponding signed increment on the other endpoint. In each free connected component adjust class sums along a spanning tree, from its leaves toward a free root; there an unmatched vertex or concurrent increment on the two ends of an internal matching edge adjusts the final class sum. For a component of two completely paired classes, adjust the first class along a single edge and the second sum follows from the applicable summed equation. Now split each internal pair's first margins arbitrarily subject to \eqref{marg-s}. In a class with other vertices choose their first margins to attain the prescribed first total; in an internally exhausted class the chosen total and difference ensure it already. The second margins follow by the differences.

It remains to fill matrices with these rational margins. In each allowed support graph, two specified rows and two specified columns are full except for at most a partial matching of preoccupied positions. This graph is connected: if its central \(2\times2\) loses at most one edge, it is connected and every other vertex has a specified neighbor. If it loses two diagonal edges, all four used vertices have exhausted their forbidden-edge allowances; a nonspecified row connects both specified columns and a nonspecified column connects both specified rows. On a spanning tree fill successive leaves with the outstanding margin and subtract that weight at the adjacent vertex. The final vertex is satisfied by equal total row and column margins. Put all other weights zero. No nonnegative solution of this margin problem is required. This constructs the promised \(\lambda_t(k)\) without treating a grouped marking as a sum of separate markings.

For every exterior point \((k,0)\) with \(k\in\mathcal B\) use \(\Lambda_t(k,0)=\lambda_t(k)\). All nonzero points with macro-coordinate outside \(\mathcal B\) are always exterior: assign them weight one in a single fixed table and zero elsewhere. Remaining points have weight zero. For any distinct labels \(a,b\), their sum either has macro-coordinate outside \(\mathcal B\) (including zero), or has hidden color zero exactly in one prescribed phase event of its matching edge. In either case \(\sum_t\Lambda_t(v_t(a)+v_t(b))=1\). Let \(\epsilon_t\) indicate the fixed table and define actual test functions
\[
 f_t(0)=\epsilon_t,\qquad f_t(x)=-\epsilon_t+2\Lambda_t(x)\quad(x\ne0).
\]
Since \(\Lambda_t\) vanishes on directions, the marked single-direction values sum to \(-1\), the distinct sums to \(1\), and origins to \(1\). All aggregate single, repeated double, and distinct ordered double readings are thus zero, whereas the aggregate target is one. This excludes all real signed depth-two rules.

\paragraph{Depth.}
For any valid cross-class macro-edge, consider its three blocks \(u,v,u+v\) with all nine directions. The sum \(S\) of their translation-average projections is the same operator in all markings. On a binary character with trivial hidden component, the three blocks contribute values zero or three, with an even number of negative macro-character signs; \(S\) has value three or nine. For a nontrivial hidden component each block contributes one or two, the number of twos being even, giving three or five. Thus
\begin{equation}\label{depth239}
 I=(87S-17S^2+S^3)/135 .
\end{equation}
On commuting idempotent projections, its coefficients on distinct nonempty words of lengths one, two, three (one order per support) are respectively \(71/135,-28/135,6/135\), with total cost \(239/15\). This is a particular case of the interpolation method of \cite[Theorem A]{LL5}, not a new optimal cubic-cost claim. The signed certificate excludes depth two, completing the proof.
\end{proof}

\paragraph{Nonlinear recovery in the entire family.}
For any family in the definition of \(m\) (not merely the constructed ones), select three distinct omissions and the corresponding optimal linear rules. In a true marking at least two of them are exact. Their median is a blind decoder at depth two of Lipschitz constant at most five in the raw maximum norm. The signal \(f(0)=5,\ f(x)=-3\) for \(x\ne0\) has all singleton and repeated double readings \(1\) and distinct double readings \(-1\). Comparison with zero proves sharpness. Its two antipodal multiples \(\pm\varepsilon f\) can both give observed data zero under maximum-coordinate noise \(\varepsilon\), so minimax error is exactly \(5\varepsilon\). This median and noise argument is already present in \cite[Sec.~5]{LL4}.

\section{All integer orders and the upper constant}\label{sec:scale}
Put \(c_*=\frac32(\sqrt6+\sqrt2)\). Theorem~\ref{thm:group} already supplies an infinite subsequence \(r=3h^2,\ N=9h\) for powers of two \(h\ge8\), by taking three entire cosets of a space of size \(h\). To fill all orders with a small constant, two more general choices and a second form of grouping are needed.

\subsection{Two layers of macro-points}
Let \(H\) have order \(h\), with \(h\ge8\) a power of two. First use
\[
 \mathcal B=((\mathbb F_2^2\setminus\{0\})\times H)
 \cup(\{0\}\times T),
\]
where \(T\subset H\setminus\{0\}\) has size \(s\), \(0\le s\le h-1\). Put the three full cosets in separate classes, and all added points in \(X\). Every cross-class pair is valid and each full coset supplies the two specified points. Thus
\begin{equation}\label{smaller}
 p=3h+s,\qquad R=3h^2+2hs.
\end{equation}
Second, let \(K\supset H\) have order \(4h\), choose an eight-element subgroup \(L\le H\), and let \(S\subset H\) be any union of \(s/8\) cosets of \(L\), \(0\le s\le h\) a multiple of eight. Use the lower and upper layers
\[
 \mathcal B_{\rm lo}=\{(0,u):u\in K\setminus\{0\}\},\qquad
 \mathcal B_{\rm hi}=\{(1,u):u\in S\}.
\]
Balance the \(4h-1\) lower points between the three classes, requiring exactly two \(X\) and two \(Y\) points from \(H\setminus\{0\}\), the others there in \(Z\). Choose the four \(X,Y\) points and two of the remaining three \(Z\) points in \(L\setminus\{0\}\) as specified points. This is possible because \(h-5\le\lfloor(4h-1)/3\rfloor\). Divide the upper points equally into \(X,Y\). Specified points neighbor all other-class points, since \(S+L=S\). For a fixed upper point \(u\), its lower neighbors are \((u+S)\setminus\{0\}\), precisely \(s-1\) points in \(H\) including \(L\setminus\{0\}\); exactly two are its own class. All pairs of different lower points and all different upper points are valid. Therefore
\begin{equation}\label{larger}
 p=4h-1+s,\qquad R=R_0+\tfrac54s^2-3s,\quad R_0=\lfloor(4h-1)^2/3\rfloor .
\end{equation}
For \(s=0\) the same formula holds directly.

\subsection{Grouping only one type of edges}\label{sec:onegroup}
A different configuration, without universal specified points, is useful near the end of a dyadic range. Take \(T=H\cup S'\), where \(S'\) is any \(s\)-point subset of the other coset in \(H\oplus\mathbb F_2\), \(0\le s\le h\). Use the three nonzero first-coordinate cosets of \(\mathbb F_2^2\), each with the same index set \(T\). A valid cross-class edge joins indices whose sum is also in \(T\); the third block is in the third class. There are \(n=h+s\) blocks in each class, \(M=h^2+3s^2\) edges of each type (count the triples of indices). Each block has at least two neighbors of each other class: at least \(h\) for a low-index block, \(2s\) for an actual high-index block. In the phase table of Section~\ref{sec:group}, group only \(XY\) edges, retaining the whole zero row as singletons, and retain all \(XZ,YZ\) edges individually. The same exceptional-phase property and deletion witnesses hold.

We verify the signed obstruction for this less restrictive adjacency. For a fixed outside hidden-zero point its indices determine a matching \(P\) in the other two classes; its size \(d\) is between two and \(n\). Preassign weight one to each table assigned one of its edges. For each remaining table write the vector \(p_t\in\{0,1\}^P\) of its \(-1\) events. We must supply a residual vector \(b\in\mathbb Q^P\) and residual total \(L_0=3-d\) using only unassigned tables.

For \(XY\), the \(XZ(i,0)\) tables supply the unit vectors \(e_i\) on matched rows. For \(YZ\), \(XZ(0,k)\) supply the unit vectors on matched columns. If \(d<n\), an unmatched row or column supplies the zero vector, so the residual vector and total are arbitrary. If \(d=n\), in the same type use a nonmatching singleton (for \(XY\), one in row zero). Its two endpoints belong to different matching edges; its vector \(w\) is zero there and one elsewhere. The sum of its entries is \(d-2\). Assign it weight \(q=(\sum b_p-L_0)/(d-3)\); then use the unit vectors with coefficients \(b-qw\). The total is \(L_0\), and \(d=n\ge8\) makes the denominator legitimate.

For \(XZ\) the \(XY\) tables of a given row supply \(\mathbf1-e_i\), regardless of the grouping. If \(d<n\), the unmatched row supplies \(\mathbf1\); use weights \(L_0-b_i\) on the vectors \(\mathbf1-e_i\), then adjust the total using \(\mathbf1\). If \(d=n\), a nonmatching \(XZ\) singleton supplies a vector \(w\) with exactly two ones. Assign it \(q=((d-1)L_0-\sum b_p)/(d-3)\). Now \(L'=L_0-q,\ b'=b-qw\) satisfy \(\sum b'_p=(d-1)L'\); the coefficients \(L'-b'_p\) on \(\mathbf1-e_p\) have sum \(L'\) and give vector \(b'\). These are all the required weights; the physical point function of the previous proof applies.

Each valid triple of macro-blocks has nine points with the adjacency graph \(K_3\times K_3\) (different class and different color). This graph stays connected after deleting any vertex. All valid index triples are linked through \((i,0,i)\), \((0,j,j)\) and \((0,0,0)\), with overlaps containing a whole block of three points. Thus the whole direction graph stays connected after a deletion. As before this implies three-connectivity. For every cross-class valid edge the phase events zero and \(-1\) occur at least twice, using alternative \(XZ\) sources/targets or \(YZ\) targets as appropriate. Same-class pairs have macro-sums with first coordinate zero, outside the macro-set. The unique missing-table property therefore identifies the assigned \(XZ,YZ\) singletons. Two different singleton neighbors pin each block to itself. On any valid triple the three relations \(g_Y(c+1)=g_X(c)+1,\ g_Z(c+1)=g_X(c)+1,\ g_Z(c+1)=g_Y(c)+1\) force a common color translation. Linked triples force this globally. The nine-projection calculation \eqref{depth239} applies. Hence the construction satisfies the strong definition.

The \(3M\) singleton tables can be decreased by every integer from zero to \(M-2n+1\): group nonzero \(XY\) rows, leaving row zero ungrouped. In particular for \(r\ge192\), choose the largest power of two \(h\) with \(3h^2\le r\) and \(s=\lceil\sqrt{r-3h^2}/3\rceil\). Then \(0\le s\le h\). If \(s=0\) the count is exact. Otherwise \(0\le3M-r\le18s-10\) and
\[
 (M-2n+1)-(18s-10)=(h-1)^2+3s^2-20s+10>0
\]
for \(h\ge8\). This gives exactly \(r\) tables on \(9(h+s)<9h+3\sqrt{r-3h^2}+9\) directions.

\subsection{Four intervals with a uniform bound}
For \(r\ge192\) keep the largest \(h\) just defined, and \(b=h-\frac14\). Thus \(3h^2\le r<12h^2\) and
\[
 3h^2\le5h^2-2h\le R_0<6b^2 .
\]
The group lower-count requirements are met throughout the first interval by \(6p\le24h\le3h^2\), and in the second and third by \(6p\le30h\le5h^2-2h\).

\textit{First interval:} \(r\le5h^2-2h\). In \eqref{smaller} take \(s=\lceil(r-3h^2)/(2h)\rceil\), so \(s\le h-1\) and \(R\ge r\). Setting \(x=r/h^2\in[3,5]\),
\[
 N=9h+3s<\frac{3(x+3)}{2\sqrt x}\sqrt r+3
 \le\frac{12}{\sqrt5}\sqrt r+3 .
\]

\textit{Second interval:} \(5h^2-2h<r\le R_0\). Take \eqref{larger} with \(s=0\). Then \(N=12b<12\sqrt{r/5}\).

\textit{Third interval:} \(R_0<r\le6b^2\). Set
\[
 s_0=\frac65+\sqrt{\frac{36}{25}+\frac45(r-R_0)},\quad
 s=8\lceil s_0/8\rceil.
\]
The capacity at \(s=h\) exceeds \(6b^2\), since the difference is at least \(7h^2/12-8h/3-3/8>0\). Thus \(s\le h\) and \(R\ge r\). With \(x=r/b^2\in(16/3,6]\), noting that \(16b^2/3-R_0\) equals zero or \(1/3\),
\[
 N<\frac{12+3\sqrt{(4/5)(x-16/3)}}{\sqrt x}\sqrt r+
 24+\frac{18}5+3\sqrt{\frac{36}{25}+\frac4{15}} .
\]
The additive term is below 32. The coefficient is increasing on this interval: writing \(a=\sqrt{(4/5)(x-16/3)}\), its derivative with respect to \(a\) has the sign of \(16/3-5a\), positive for \(a\le\sqrt{8/15}\). Its endpoint value is \((12+3\sqrt{8/15})/\sqrt6<c_*\), because \(\sqrt{8/15}<\sqrt3-1\).

\textit{Fourth interval:} \(6b^2<r<12h^2\). Use Section~\ref{sec:onegroup}:
\[
 N<9h+3\sqrt{r-3h^2}+9
 \le9b+3\sqrt{r-3b^2}+45/4\le c_*\sqrt r+45/4,
\]
where the last coefficient follows from monotone decrease of \((9+3\sqrt{x-3})/\sqrt x\) for \(x>6\).

For \(r\le191\) the following concrete sets complete the bound. For \(3\le r\le7\) use the wheel and six-direction examples of Appendix~\ref{app:construct}; for \(8\le r\le56\) use the graph construction there, of size \(r+u\) with \(u\le14\). At both endpoints \(r+14<c_*\sqrt r+32\), hence also at interior points by concavity. For the remaining orders apply Theorem~\ref{thm:group} to the following macro-sets:
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
Range of \(r\)& \(p\)& class sizes& bound on min. & \(R\)&\(N\)\\
\midrule
57--75&15&5,5,5&57&75&45\\
76--84&18&6,6,6&72&84&54\\
85--101&21&6,7,8&85&114&63\\
102--191&24&8,8,8&102&192&72\\
\bottomrule
\end{tabular}
\end{center}
For 15 use all nonzero points of \(\mathbb F_2^4\). For 18, take three nonzero first coordinates with identical six-point index set \(\{0,1,2,3,4,5\}\) in \(\mathbb F_2^3\) (binary integers); indices zero and one are specified, since addition by one preserves the set. Each of the three types has \(4^2+3\cdot2^2=28\) valid edges. For 21, take the fifteen nonzero points in the lower layer of \(\mathbb F_2\oplus\mathbb F_2^4\) and the six upper indices \(\{2,3\},\{4,5\},\{6,7\}\). These pairs lie in classes \(X,Y,Z\) respectively, in both layers, and are specified in the lower layer. Assign lower index 1 to \(Z\), and distribute 8 through 15 so the lower class sizes are \(4,5,6\). Distinct pairs of indices add into the third pair, verifying all specified adjacencies. There are \(74\) lower cross-edges, \(12\) upper cross-edges and \(24+4\) edges between layers; the last four use lower index 1 and the four non-\(Z\) upper points. Thus \(R=114\). For 24 use \eqref{smaller} with \(h=8,s=0\). The bounds on \(N\) are below \(c_*\sqrt r+32\) already at the left endpoints. Altogether
\begin{equation}\label{ultimate-upper}
 m^+(r)<c_*\sqrt r+32\qquad(r\ge3).
\end{equation}

\section{Two exact nine-direction families}\label{sec:nine}
Appendix~\ref{app:small} proves \(N\ge9\) for \(r\ge5\). We exhibit both \(r=5\) and \(r=6\) on the same physical set
\[
 D=\{1,2,3,4,5,6,8,9,10\}\subset\mathbb F_2^4
\]
using binary integers and xor addition; labels run from 0 to 8. In the default labeling the physical triangle graph contains 012 and every other label has at least two neighbors in it. It stays connected after deleting a point, so the crossing-triangle argument of Section~\ref{sec:group} proves three-connectivity. Each row below is a bijection to \(D\).

\subsection{Five markings}
The markings and all triangle sets are as follows.
\begin{center}\small
\begin{tabular}{rll}
\toprule
\(t\)& direction list& triangles\\\midrule
0&1,2,3,4,5,6,8,9,10&012,034,067,135,168,245,278\\
1&6,10,1,2,4,8,5,3,9&034,067,135,178,237,246,258\\
2&4,1,5,8,10,9,6,2,3&012,067,135,178,268,347,458\\
3&4,1,5,2,6,3,10,9,8&012,034,135,178,245,368,567\\
4&1,2,3,5,4,6,9,8,10&012,034,067,145,178,235,268\\
\bottomrule
\end{tabular}
\end{center}
For the five omissions the unique common triangles are \(T_0=178,T_1=012,T_2=034,T_3=067,T_4=135\), giving sharp cost five. An endomorphism must preserve each \(T_i\) and act injectively on it. Their intersections fix labels \(0,1,3,7\); the remaining label in each triangle is then forced. Thus only the identity preserves all relations.

For the signed obstruction the following five rows give actual function values on points \(0,\ldots,15\), in that order:
\[
\begin{pmatrix}
1&3&1&3&1&1&1&3&3&1&-1&1&1&1&1&1\\
0&-2&2&0&-2&-2&0&0&0&0&-2&2&0&2&-2&0\\
0&0&0&0&-2&-2&0&0&-2&-2&0&0&2&-2&0&0\\
0&0&0&0&-2&-2&0&0&0&-2&-2&2&0&0&0&2\\
0&0&0&2&0&-2&0&2&0&0&0&0&0&0&0&0
\end{pmatrix}.
\]
The point-value identities are \(\sum_t f_t(0)=1,\ \sum_t f_t(v_t(i))=-1\) and \(\sum_t f_t(v_t(i)+v_t(j))=1\) for every distinct pair. For instance pair \(15\) has physical sums \(4,2,8,2,4\) and values \(1,2,-2,0,0\). These finite identities are directly checkable by xor on the rows and imply the aggregate reading certificate as in Section~\ref{sec:group}. The pair 15 has outputs \(3,3,3,3,4\), so the four-label cubic formula of Appendix~\ref{app:construct} applies. This is a strong example with \(N=9\).

\subsection{Six markings: mixtures are essential}
Use instead the tables
\begin{center}\small
\begin{tabular}{rll}
\toprule
\(t\)& direction list& triangles\\\midrule
0&1,2,3,4,5,6,8,9,10&012,034,067,135,168,245,278\\
1&1,6,10,4,8,2,5,9,3&036,047,058,135,168,245,278\\
2&4,1,3,2,6,5,8,10,9&015,034,123,168,245,278,367\\
3&4,8,3,5,6,2,1,10,9&036,045,157,168,234,256,278\\
4&4,1,10,6,2,8,5,9,3&016,034,148,157,245,278,368\\
5&1,2,3,5,9,10,4,8,6&012,036,047,157,168,238,245\\
\bottomrule
\end{tabular}
\end{center}
The deletion witnesses have equal weights on the listed pairs \(W_i\) with the listed output multiset \(Z_i\) (divide frequencies by the row length):
\[
\begin{array}{c|l|l}
 i&W_i&Z_i\\\hline
 0&24,04,15,36,16,28&0,3,5,7,7,8\\
 1&24,04,28&3,5,7\\
 2&24,04,15,68,06,28&1,3,3,5,7,7\\
 3&24&5\\4&16&8\\5&28&7
\end{array}
\]
For the first three rows the output sequences in successive retained tables (edges ordered as written) are
\[
\begin{array}{c|lllll}
0&573087&530787&357087&537807&577083\\
1&537&537&357&537&573\\
2&533177&573137&357137&537317&577133
\end{array}
\]
and the last three are verified by the single common triangles. Equation~\eqref{eq} yields the original common rules of cost five. In fact the first three normalized pair vectors are unique. Intersect the five internal-pair sets and the labels obtainable from that intersection; then discard any edge with an output outside the common output-label set. Nonnegativity allows only the resulting support, displayed in the last column:
\[
\begin{array}{c|l|l|c}
 i&\text{common internal pairs}&\text{common output labels}&\text{retained}\\\hline
0&03,04,15,16,18,24,25,28,36,45,68&0,3,5,7,8&W_0\\
1&03,04,15,16,18,24,25,28,45,68&3,5,7&W_1\\
2&03,04,06,15,16,18,24,25,28,45,68&1,3,5,7&W_2
\end{array}
\]
Writing weights down the ordered supports as \(a,b,c,d,e,f\) (only three for row 1), comparing output coordinates 0 and 3 in row 0 gives \(d=c=e,\ c=b=a=f\). In row 1 coordinate 3 gives \(a=b=c\). In row 2 coordinates 1 and 5 give \(d=e,\ a=b\), and coordinate 3 gives \(b+c=c+e=a+e=b+d=e+f\). All weights are equal on each retained support, hence uniquely normalized. In particular these omissions admit no common triangle and their witness supports cannot be reduced to single pairs.

The collective relation core is again pointwise rigid: the intersections of the tables after omitting 3,4,5 respectively give just \(245,168,278\), and the intersection of tables 3,4,5 gives just \(157\). Their overlaps fix \(2,8,7,5,1,4,6\); table zero then fixes 0 by \(012\) and 3 by \(034\). The signed certificate is the six functions below:
\[
\begin{pmatrix}
1&-3&1&1&9&1&-1&-1&1&1&1&1&1&1&1&1\\
0&0&0&-2&-4&0&0&2&0&2&0&0&10&0&0&0\\
0&-2&-12&0&0&0&0&0&0&0&0&0&0&-2&0&0\\
0&0&0&-2&0&2&-2&0&0&0&-4&6&0&2&0&0\\
0&0&0&0&2&-2&2&0&0&0&0&0&6&0&0&0\\
0&0&0&0&0&2&0&0&0&0&0&2&-6&0&2&0
\end{pmatrix}.
\]
As before the target total is 1, every marked singleton sum is \(-1\), and the 36 distinct pair-sum totals are 1. For example pair 03 has physical sums \(5,5,6,1,2,4\), giving values \(1,0,0,0,0,0\). This verifies signed infeasibility by the original word averages, including both orders and repetitions. The physical sum of labels 0,3 is alternately labeled 4 or 6, so the same four-label cubic formula gives depth exactly three. The two examples prove
\[
 m(5)=m^+(5)=m(6)=m^+(6)=9.
\]
The preceding exclusions and Appendix~\ref{app:construct} similarly give \(m(3)=m^+(3)=6,\ m(4)=m^+(4)=8\). At \(r=7\) these arguments only show \(9\le m(7)\le m^+(7)\le14\). Neither the exact integer function beyond six nor equality \(m=m^+\) for every order nor the best asymptotic coefficient is established. In particular the \(\limsup\) lower bound in \eqref{limsup-lower} does not prescribe that coefficient.

\paragraph{Acknowledgment.} The authors used ChatGPT to assist with this research.

\noindent When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\appendix
\section{Analytic exclusions in small direction sets}\label{app:small}
We use \(\ell\) here only for a label (not for the number of participating directions). In any example of size at least four, a full-row-rank binary representation \(H\) and a matrix \(J\) whose rows form a basis of \(\ker H\) both have nonzero distinct columns. For \(J\), a zero column would make the corresponding element a coloop; equal columns would make their deletion lower the primal rank and give a two-separation. Thus \(N\le2^d-1,\ N\le2^{N-d}-1\) for rank \(d\). Size at most three cannot obstruct: the triangle needed even for a single rule would be the same label triangle in every table. Hence \(N\ge6\). At \(N=6\) the rank is three and the set is a punctured Fano plane; at \(N=7\), rank three gives the full Fano plane with a uniform-pair common rule for every marking, and rank four gives its dual with no triangle (the nonzero dual row combinations have weight four). No seven-point set works.

\subsection{The six-direction exclusion}
For the punctured Fano plane take \(D=\{1,\ldots,6\}\) in binary notation, missing point 7. The exterior pairs form a perfect matching \(M\). Its three complementary two-point cosets are crossed by four triangles, exactly the transversals of one of the two parities. Every matching and either parity arise, so there are thirty possible triangle tables. Identical tables have identical constraints, including the single exterior sum, and cannot both be essential. Two distinct triangles in a table intersect in one label. For a nonnegative witness let \(c_i=z_i+\sum_{j\ne i}q_{ij}\) denote its singleton coefficient, now also the probability of label \(i\) being in the random completed triangle. For every table,
\[
 c_i+c_j=1\ (ij\in M),\qquad p(T)=(\sum_{i\in T}c_i-1)/2 ,
\]
where \(p(T)\) is the mass of triangle \(T\). A common triangle gives a single-edge witness. A common exterior pair \(ij\) gives a common witness by uniformly choosing the four edges from \(i\) to the other four labels. We show that no family of \(r\ge4\) tables with every triple admitting cost five can be infeasible for signed linear recovery.

Two matchings may be equal, have one common edge, or be disjoint. In the first case the two distinct tables have no common triangle; in the others their unions outside common edges are alternating four- or six-cycles, and they have respectively two or zero, or one or zero, common triangles.

If two tables share an exterior pair but no triangle, relabel them as
\[
 A=(123,145,246,356),\quad X=(124,136,235,456).
\]
Here a triple denotes an unordered triangle and the common exterior pair is \(34\). This normal form follows by numbering the alternating four-cycle and orienting the two remaining labels so \(123\) is a triangle in \(A\). The only common internal edges incident neither to 3 nor 4 are \(12,56\); their outputs in \(A\) are 3 and in \(X\) are 4, and no common internal edge in \(X\) outputs 3. They therefore have zero mass. All positive pairs connect \(\{3,4\}\) to the other four labels and \(z_3=z_4=0\). If a third table lacks exterior pair 34, its two triangles containing exactly one of 3 and 4 meet at a label \(x\) in the other four. Hence \(c_x=1\). The old matching conditions give \(c_1=c_2=1-c_5=1-c_6\); consequently either 1 and 2 or 5 and 6 occur with probability one. But their third label is 3 in \(A\) and 4 in \(X\), impossible with common \(c\). Thus every other table shares exterior pair 34, giving a full rule.

Next, three tables with pairwise common triangles and a common cost-five rule must share a triangle. If a pair shares two triangles, its normal form is \(A\) and \((123,146,245,356)\). A third table avoiding both common triangles would contain one of \(145,246\) and one of \(146,245\); these always share two labels. Otherwise all three pairs share exactly one triangle. Normalize the first two to
\[
 A,\quad C=(123,146,256,345).
\]
Their exterior matchings are disjoint and the common transversal is \(U=123\) (the other is \(V=456\)). Alternating matching conditions make \(c\) constant \(p\) on \(U\) and \(1-p\) on \(V\). If the third misses 123, it must choose one other triangle from each, with a one-label intersection. The rotation \((123)(465)\) reduces the choice to \(246,345\); the two completions are one containing 123 and \(Z=(125,136,246,345)\). The latter has pair 23 exterior, forcing \(p=1/2\) and hence every triangle mass \(1/4\). Among common internal edges, 125 in \(Z\) can receive mass only from 12, and 136 only from 13. These two masses \(1/4\) make the mass of 123 in \(A\) at least \(1/2\), contradiction. Now if every pair of the entire family has common triangles, a pair with exactly one supplies a common triangle to all, by the triple assertion. If every pair has two, their perfect matchings have one common edge pairwise. Take two matchings with common edge \(e\); their other two edges on each side meet every edge of the other matching. Any third matching meeting both must contain \(e\). Again a full rule exists.

It remains to consider a disjoint-matching pair with no common triangle. Such a pair must exist if neither preceding case applies: for two parity tables on one matching, any third matching either meets it in one edge or is disjoint, and one of the two parity tables then has no common triangle with the third. Normalize the disjoint pair as
\[
 A,\quad B=(126,134,235,456),\quad
 M_A=(16,25,34),\quad M_B=(15,24,36).
\]
Their common transversals are \(U=123,V=456\), with the former in \(A\) and latter in \(B\). The remaining cross matching is \(M_*=(14,26,35)\). The matching of any possible third table has either three or one cross edges between \(U,V\). With three: \(M_A,M_B\) permit their other parity only; \(M_*\) removes every cross edge, so the remaining same-side edges have output on \(U\) in \(A\), on \(V\) in \(B\), giving no probability. A different cross matching meets each in one edge, and the previous common-edge case forces it to share two triangles with each; this requires simultaneously choosing \(U\) and \(V\), impossible. With one cross edge in \(M_*\), use the rotation \((123)(465)\) to take 14, forcing matching \(14,23,56\). The symmetry \((14)(26)(35)\) exchanges \(A,B\) and swaps the two parities on this matching. The candidate \(Z\) above has the same contradiction (the union of exterior pairs of \(A,B\) equals that of \(A,C\)). With the cross edge in \(M_A\) or \(M_B\), the other two pairs are forced and only the parity sharing triangles with the intersected old matching is permitted.

For explicitness the surviving third-table candidates, together with \(A,B\), are listed below. The two groups are \(\{C,F,G,H\}\) and \(\{D,E,J,K\}\).
\begin{center}\small
\begin{tabular}{ccl}
\toprule
Table& Marking&Triangles\\
\midrule
A&123456&123,145,246,356\\
B&124563&126,134,235,456\\
C&123564&123,146,256,345\\
D&124356&124,135,236,456\\
E&125436&125,134,246,356\\
J&126453&126,145,234,356\\
K&162543&136,145,235,246\\
F&125463&126,134,245,356\\
G&126543&126,145,235,346\\
H&162345&134,156,235,246\\
\bottomrule
\end{tabular}
\end{center}
Two candidates in the same group cannot occur: \(C\) with any of \(F,G,H\) shares an exterior edge but no triangle, and \(A\) and \(B\) then have no common exterior pair with this group. Two of \(F,G,H\), with \(A\), have pairwise but no triple common triangle. The second group is the image of the first under \((14)(26)(35)\). Therefore \(r\le4\); for four tables choose one from each group. Rotation \((123)(465)\) and the just-used symmetry reduce the sixteen possibilities to \(CD,CE,EF,EG\) (orbit sizes \(1,6,6,3\)). For each representative the following signed edge weights give a full rule via Lemma~\ref{prob}; \([ij]\) denotes a unit edge and \(d\) is the common denominator. Direct reading of the listed triangles and exterior complements gives \(E_tq=0,\ P_tq=z,\ \sum q=1\).
\[
\begin{array}{c|r|l|c}
 \text{four}&d&dq&dz\\\hline
 ABCD&6&[12]+[13]+[14]+[23]+[26]+[35]&(1,1,1,1,1,1)\\
 ABCE&8&[12]+[14]+[25]+[26]+[45]+[46]+[56]+2[35]-[16]&(1,1,2,1,1,2)\\
 ABEF&4&[25]+[26]+[35]+[45]+[56]-[16]&(1,0,1,1,0,1)\\
 ABEG&4&[12]+[14]+[35]+[46]&(0,1,1,0,1,1)
\end{array}
\]
Thus even allowing all signed coefficients gives no six-direction conflict of order at least four. The sharp costs of these four representative formulas need not be used for the present exclusion.

\subsection{Eight directions cannot support order five or higher}
Assume \(r\ge5\) and all proper subfamilies have cost-five rules, but the full family has no signed depth-two rule. As above define the normalized inclusion vector \(c\). For a nonempty set of \(k\) tables their common nonnegative witness span has dimension at least \(r-k\), by the deletion-witness argument in Proposition~\ref{lower}.

The rank and corank are four. No hyperplane contains more than five directions, as deleting two cannot lower rank. Starting with a triangle and its two-dimensional span, two of the remaining five points share one of the three nonzero quotient cosets. Thus some hyperplane has exactly five directions. In binary coordinates take them as \(1,2,3,4,5\), with triangles 123 and 145. The three sums of the outside points form a projective line, of which at least one is in these five points. All three cannot be included, as then six directions are contained in the span of the outside points, of rank at most three. If exactly one sum is included, it is 1 (the sum of the missing two points 6 and 7). The triangle table is three petals with a common center, plus an isolate. If exactly two sums are included, they belong to different noncentral petals, giving the four-cycle wheel of triangles. In the latter case the four shared vertices span all directions and therefore form a basis. This also proves the physical capacity at size eight.

\paragraph{Stars.}
In a three-petal table its center has \(c_x=1\). If two tables have different centers, every witness retaining them must choose their unique triangle containing both centers, in the first table. Delete each of two different other tables: both witnesses have the same inclusion vector, forcing that triangle in every retained table. Together they cover the family, impossible. So all centers coincide. The other seven labels form three pairs and an isolated label in each table; append a formal auxiliary vertex \(*\) paired with the isolate, obtaining a matching on eight vertices. For any subfamily a cost-five rule exists exactly if the union of its matchings is disconnected. Necessity: every paired endpoint has the same \(c\), the isolate and \(*\) have zero. Sufficiency: for a component excluding \(*\), choose uniformly the pairs joining its labels to the common center; their output is permuted inside that component by all tables. The full union should be connected and minimally so under deleting a matching. But after the first matching there are four components; every later matching must strictly merge components, as a redundant merging step remains redundant at the end. Thus there are at most four tables, contradiction.

\paragraph{Wheel preliminaries.}
Write the four triangles of a table as \(T_i=\{a_i,b_i,a_{i+1}\}\) (indices modulo four), with spokes \(a_i\) and rims \(b_i\). Opposite triangles are disjoint, adjacent ones meet in one label. If two tables have identical triangle sets their markings differ by a physical linear isomorphism, since the four spokes form a basis and determine the rims; they cannot both be essential. Let \(V_A\) be the span of triangle indicators of table \(A\). The triangle masses \(p_i\) give
\begin{equation}\label{wheelinc}
 c_{b_i}=p_i,\qquad c_{a_i}=p_{i-1}+p_i.
\end{equation}
The possible support sizes of an inclusion vector having positive mass on one, two adjacent, two opposite, three, or four triangles are \(3,5,6,7,8\). By a star \((x,W)\) we mean the two adjacent triangles at \(x\) and their four other labels \(W\), ignoring their pairing. If every table has this star, the four edges \(xw\) have common uniform output; conversely a witness with
\begin{equation}\label{star}
 c_x=1,\quad c_w=1/2\ (w\in W),\qquad c_i=0\text{ elsewhere}
\end{equation}
forces that star in every retained table.

For two tables, their common internal edge weights are a nonnegative balanced directed flow on the graph of old-to-new outputs. Such a flow decomposes into directed simple cycles by following a positive edge until a cycle is found and subtracting its minimum weight; self-loops are common triangle edges. Also form a bipartite graph whose two vertex classes are the triangles in the two tables, with each common internal edge joining its two containing triangles. A common triangle gives an isolated three-parallel-edge component. Remove these. The rest is simple of degree at most two: three edges of a triangle cannot lie in three different triangles of the other wheel, which would then intersect pairwise. Keep only edges positive in some common witness, so all retained edges may be made simultaneously positive by averaging witnesses. The map from this witness span to \(c\) has kernel exactly the vectors of zero total weight at each triangle (\eqref{wheelinc}); paths contribute zero and cycles at most one dimension each. A six-cycle would require three pairwise-intersecting triangles on one side. A four-cycle is a common star with different pairings, since the two shared edges of each of its triangles must contain the same center.

\paragraph{Case I: a pair \(A,B\) with no common triangle.}
Their common witness span has dimension at least \(r-2\ge3\). First suppose \(\dim(V_A\cap V_B)\ge3\). Substitute the four \(B\)-spoke equations into \eqref{wheelinc} of \(A\): their residuals on \(p\) have rank at most one. They cannot kill a coordinate vector \(p_i=1,p_j=0\ (j\ne i)\), because the resulting indicator of \(T_i\) would then belong to \(V_B\) and, by the rim coordinates, to its nonnegative triangle cone, making \(T_i\) a common triangle. Thus rank is one and any nonzero residual has all four coordinates nonzero. It has both signs by the existence of a common nonnegative witness. Write \(S_j\) for indices of triangles of \(A\) containing label \(j\), either one index or adjacent two. The residual at a \(B\)-spoke \(x\) with neighboring \(B\)-rims \(y,z\) is \(\mathbf1_{S_x}-\mathbf1_{S_y}-\mathbf1_{S_z}\). When nonzero its positive support is exactly \(S_x\): if an index of \(S_x\) were subtracted, avoiding zero would require both subtraction sets there, making \(xyz\) an \(A\)-triangle whose three index sets total at most three coordinates, contradiction. Hence there are at most two nonzero spoke rows, as their distinct index supports must be either the positive or negative support of the one residual. A zero row has two adjacent singleton index sets summing to their adjacent pair. Thus at least two \(B\)-spokes coincide with \(A\)-spokes and retain their neighboring rim labels. They cannot be adjacent (a common triangle would follow), so are opposite. The four rim labels are consequently unchanged as a set; the two remaining spoke rows have all four coordinates nonzero, requiring their two rim pairs to be the complementary pairs. This is exactly an exchange of the other two opposite spokes, treated below.

Now \(\dim(V_A\cap V_B)\le2\), so some cycle in the bipartite graph is necessary. If two four-cycles occur, both tables share two opposite complete stars, with common neighbors equal to the other two spokes; within each star these two common spokes must be in different triangles, and the pairings differ. This again exchanges opposite spokes. If precisely one four-cycle and no other cycle, dimension is at most three, hence exactly three and \(r=5\). The common star has two independent two-edge cycle witnesses with disjoint output pairs in \(W\), both having inclusion vector \eqref{star}. For any other table, the residual on this three-dimensional witness span has rank at most one, since the two omitted-other-table witnesses are independent. Merge exterior outputs as one symbol; nonnegativity makes the external zero test exact. If one cycle has zero residual, the star is preserved. Otherwise their nonzero residuals have disjoint positive supports, and total coordinate sum zero, so rank at most one makes them negative multiples of each other. A positive convex combination again has zero residual and inclusion \eqref{star}. Thus all tables retain the star, contradiction.

The remaining graph possibility is an eight-cycle. Number its triangles \(T_i,S_i\) so that \(S_i\) meets both \(T_i,T_{i+1}\) in edges. The common label of adjacent \(S_{i-1},S_i\) in \(T_i\) cannot be an \(A\)-rim: its inclusion weight from \(A\) would be the mass of \(T_i\), while on the \(B\) side it is strictly larger, due to positivity of all eight bipartite edges. Consequently the two wheels share their spoke set. The four common labels are distinct choices from \(\{a_i,a_{i+1}\}\), hence all choices are consistent. Reversing the order if necessary gives \(S_i=\{a_i,b_{i+1},a_{i+1}\}\). The eight common internal edges decompose into three disjoint directed cycles: two two-cycles on edges \(\{a_{i+1},b_{i+1}\},\{a_{i+3},b_{i+3}\}\) for \(i=0,1\), with output pairs the corresponding opposite spokes; and a four-cycle on all adjacent spoke pairs, with output the four rim labels. Thus the dimension is three, \(r=5\), and each other table has residual rank at most one. The three cycles have disjoint output supports, so at most two residuals are nonzero (among collinear nonzero sign-changing vectors two must have the same sign orientation). If both two-cycles survive, each has its two outputs arranged as in \(A\) or in \(B\), consistently (otherwise two adjacent triangles share an edge); this forces \(A\) or \(B\), retaining also the four-cycle. If the four-cycle fails, at least one two-cycle survives and the other has residual negatively proportional to that of the four-cycle. Consequently all four spoke pairs must remain internal, since the residuals have no exterior component (a single exterior coordinate could not cancel with a residual of the opposite sign there unless both were internal). The surviving two-cycle fixes two opposite triangles covering disjoint consecutive spoke pairs and two rims. The other spoke pairs are disjoint and must use the remaining two triangles, giving the remaining two rims since every point occurs and the unused rims require one each. Their combined output is all rims once, so the four-cycle survives after all. Every table therefore retains the four-cycle, a full witness.

\paragraph{Case II: the opposite-spoke exchange.}
Use the normal form \(A=(xap,xbq,yas,ybt)\), \(B=(xbp,xaq,ybs,yat)\). Here letters \(p,q,s,t\) are labels. Every other table \(C\) has a common triangle with each of \(A,B\): a no-common-triangle pair, by Case I, would have to arise from an opposite-spoke exchange; its difference from the other table would then be two opposite exchanges and not one. Two triangles from the different tables at the same center share an edge, so by symmetries assume \(C\) retains \(xap\) and either \(ybs\) or \(yat\). Call its \(x\)-star complete if it retains both \(x\)-triangles from \(A\), and its \(y\)-star complete if it retains both \(y\)-triangles from \(B\).

All common nonnegative weights for \(A,B\), unnormalized, have the form
\begin{align*}
 q_{xa}=q_{xb}&=\alpha,& q_{ya}=q_{yb}&=\beta,\\
 q_{xp}=P,\quad q_{xq}&=Q,&q_{ys}=S,\quad q_{yt}&=T,\\
 P+S&=Q+T=k,&
 z_p=z_q&=\alpha,\quad z_s=z_t=\beta,\quad z_a=z_b=k ,
\end{align*}
with other coordinates zero, by comparing all eight common edges.

If the \(x\)-star is incomplete and \(\alpha>0\), in \(C\) edge \(xb\) must output \(s\) or \(t\): outputs \(a,p\) share an edge with \(xap\), \(q\) completes the star, and \(y\) has zero mass. Thus \(\beta>0\), and the four center-leaf edges \(xa,xb,ya,yb\) must lie in different triangles (same-center combinations are excluded by a retained triangle and cross-center combinations by zero outputs \(x,y\)). The spokes of \(C\) are then \(x,y,a,b\). It exchanges rim \(q\) with one rim at \(y\); matching the output laws forces \(\alpha=\beta\), and the two exchanged center-rim edges have zero mass. If \(C\) includes \(ybs\), this gives \(Q=T=0\); otherwise \(Q=S=0\) and possibly \(P=T\), but \(xp,yt\) both output \(a\) rather than supplying any mass at \(b\). In either case \(k=0\). The symmetric statement holds for incomplete \(y\)-star and \(\beta>0\).

If both stars are incomplete, the remaining case \(\alpha=\beta=0\) forces \(Q=0\), as a positive \(xq\) must output \(a\) (overlap with \(xap\)) or \(b\) (complete the star). The symmetric absent rim has weight zero too, and the preceding \(k=0\) argument applies. Thus the three-table witness span is at most one-dimensional, contradicting \(r-3\ge2\). If only the \(x\)-star is complete, then \(\beta=0\) by the symmetric exchange argument. Its \(p,q\) outputs are already supplied by \(xa,xb\), and \(s,t\) have zero mass. The missing \(y\)-rim edge could only output \(a,b\), forbidden by edge overlap or star completeness, so has zero mass. The retained \(y\)-rim edge changes output between \(A\) and \(C\), while \(x\)-edges do not, hence also has zero weight. Thus \(P=Q\), \(\alpha+\!P>0\), and the normalized inclusion is \eqref{star} for \(x\) and its four neighbors. Every other table belongs to a proper subfamily with \(A,B,C\) and has that star. The case of only complete \(y\)-star is symmetric. Finally if all other tables have both complete stars, the family has a common star anyway. This exhausts the no-common-triangle pair case.

\paragraph{Case III: every pair has a common triangle.}
Their collective triangle intersection is empty. Take a minimal subfamily with empty intersection; its size \(k\) lies between three and five. For each of its tables choose a triangle \(T_i\) in all the others and not in table \(i\). These are distinct. If \(k=5\), every four of the five triangles form a four-cycle of intersections. Summing the five edge counts gives 20, whereas each edge is counted three times, contradiction. If \(k=4\), every three \(T_i\)'s form a three-vertex path, so their intersection graph is triangle-free with four edges, a four-cycle. They use all eight labels. Table \(i\) replaces \(T_i\) by \(S_i\ne T_i\) disjoint from \(T_{i+2}\) (indices cyclic). In the proper four-table subfamily every positive edge belongs to some \(T_j\), since otherwise it would belong to all \(S_i\), whose intersection is empty. Compare its output \(z^0\) using the triangles \(T_j\). In table \(i\) only edges of \(T_i\) can change output, to labels outside \(T_i\); thus the negative support of \(z-z^0\) must lie in every \(T_i\), hence be empty. The equal total then gives \(z=z^0\), forcing all edges on each \(T_i\) to have zero weight. Contradiction.

For \(k=3\), take \(A,B,C\) with pairwise but no triple-common triangles. If every pair shares at least two, the six triangles in their pairwise intersections occur pairwise together in some table, so any two share at most one label. A positive edge cannot lie in two of them, nor in a triangle shared by all three, impossible. Thus \(A,B\) share exactly one triangle \(T\), absent from \(C\). Project their three-table witness span off the three edges of \(T\). The projection is injective: any difference supported on \(T\)'s edges with equal \(A,C\) output must vanish, since the \(A\)-outputs are the three labels of \(T\) and the \(C\)-outputs (on available edges) lie outside. For \(A,B\) removing \(T\)'s self-loop edges preserves nonnegativity and output equality; the remaining span has dimension at least \(r-3\ge2\).

We claim the remaining triangles of \(A,B\) contain a common star of different pairings. A bipartite four-cycle would give one; otherwise the remaining bipartite graph is acyclic (six-cycles are impossible, and each side has only three triangles). Then the \(q\mapsto c\) map is injective. The intersection of the convex hulls of their remaining three triangle indicators has dimension at least one and has at least two extreme points. At each extreme point at least one triangle mass on one side is zero, since otherwise a line in the affine intersection could be varied in both directions. From the support sizes in \eqref{wheelinc}, the other side has at most two positive triangles as well; neither has just one, since there is no common triangle remaining. When the two triangles are adjacent in both tables, their center has mass one; unequal weights determine the two leaf pairs uniquely and would give common triangles. Equal weights give a common star. For opposite triangles, unequal weights also determine the two triangles; equal weights give at most one extreme point, because opposite triangles in the remaining three-triangle path are unique. At least two extreme points force a common star.

Normalize now
\[
 A=(xab,xcd,afg,v\ell h),\qquad
 B=(xac,xbd,afg,w\ell'h)
\]
with \(T=afg,\ v\in\{c,d\},w\in\{b,d\}\), \(\ell,\ell'\in\{f,g\}\); the remaining triangle in each case links \(T\) to the other star triangle using the eighth label \(h\). The common nonnegative flows after removing \(T\) are nonnegative combinations of the following two-cycles (the weight is assigned to both edges, summing weights for repeated edges):
\[
\begin{array}{c|c|c|c}
 &\text{edges}&A\text{ outputs}&B\text{ outputs}\\\hline
 \alpha&xa,xd&b,c&c,b\\
 \beta&xb,xc&a,d&d,a\\
 \gamma&xa,fh&b,c&c,b
\end{array}
\]
The last row exists only when \(v=c,w=b,\ell=\ell'=f\), up to exchange of \(f,g\). Indeed the only possible further common edge of the last triangles is \(dh\), with distinct \(f,g\) outputs impossible to balance, or \(\ell h\) with outputs \(v,w\); if these belong to distinct output pairs \(\{b,c\},\{a,d\}\) a one-way cross-edge cannot balance. The remaining choice is exactly the displayed \(\gamma\).

Average enough three-table witnesses to make all available positive edges positive simultaneously. At least two of the cycle coefficients are positive by the projection dimension. Suppose \(\gamma>0\). The third table \(C\) must share a triangle with each of \(A,B\) outside \(T\). It cannot share star triangles from both sides (two-label overlap), nor both last triangles \(cfh,bfh\). By symmetry assume \(C\) contains \(cfh\) and either \(xac\) or \(xbd\). The first option makes \(xa,fh\) both output \(c\) in \(C\), giving at least \(\alpha+2\gamma>\alpha+\gamma=z_c\) computed in \(A\) apart from \(T\), which never outputs \(c\). With \(xbd\), if \(\beta>0\) then \(xa,xc\) must both belong to the other triangle through \(x\), forcing \(xac\). Otherwise \(\alpha>0\). Triangles \(xbd,cfh\) are opposite in \(C\), so every other triangle meets \(xbd\); no edge of \(T\) can output \(c\), as such a triangle would be disjoint from \(xbd\) yet different from \(cfh\). Now \(xd\) outputs \(b\), \(fh\) contributes only \(\gamma\) at \(c\); to obtain \(z_c=\alpha+\gamma\) requires \(xa\) to output \(c\), contradiction. Thus there is no positive \(\gamma\) in the common span.

It follows that \(\alpha,\beta>0\) in the averaged witness and \(C\) contains the star \((x,\{a,b,c,d\})\). For any common witness, \(f,g\) outputs of \(A\) can only come from \(T\). In \(C\), star edges output star leaves, and \(T\)-edges cannot output labels in \(T\); so weights on \(af,ag\) vanish. If the star pairing of \(C\) is that of \(A\) or \(B\), the outputs on all four center edges already balance, and \(fg\) cannot have positive weight. For the third pairing \((ad)(bc)\), the residual of the center-edge weights (new minus old) is
\[
 (\alpha-\beta)(\mathbf e_a+\mathbf e_d-\mathbf e_b-\mathbf e_c).
\]
Unless zero it has four nonzero coordinates, impossible to cancel with a single edge \(fg\). Thus \(fg\) is zero also in that case. Every common three-table witness now has inclusion \eqref{star}. Each remaining table retains this star by taking it with \(A,B,C\) in a proper subfamily. This is the final contradiction.

All cases used nonnegative deletion witnesses without a common-triangle assumption. They show \(N\ge9\) for every \(r\ge5\), even without the core condition. Together with the analytic exclusions for \(N\le7\), this supplies the small-order lower bounds used in the main theorem.

\section{Small and auxiliary upper constructions}\label{app:construct}

The following examples handle the finite initial range.

\paragraph{The wheel.} For \(r\ge4\) use indices modulo \(r\). At position \(i\) let \(a_i,b_i\) represent \(x_i=e_i,\ y_i=e_i+e_{i+1}\). Marker \(t\) swaps just \(a_t,b_t\). The physical triangles are exactly \(\{x_i,y_i,x_{i+1}\}\): two unit vectors must be endpoints of the third edge, and three rim edges cannot form a cycle. The marked triangles are \(H_i=\{a_i,b_i,a_{i+1}\}\) for \(t\ne i+1\) and \(H'_i=\{a_i,b_i,b_{i+1}\}\) for \(t=i+1\). A deleted marking leaves its missing \(H_i\) as a common triangle. The remaining arcs of the ring of physical triangles still connect all surviving vertices after removing a point \emph{from the hyperedges} (retaining their monochromatic remainders in a putative separation): at most one of the consecutive overlaps is lost. Hence the minority-vector argument above excludes a two-separation; connectedness excludes a one-separation. Each \(H_i\) occurs in precisely the tables except \(i+1\); no other triangle has this occurrence set or a larger one. Any relation-preserving endomorphism fixes \(H_i\) setwise. Consecutive intersections then fix every \(a_i\), hence every \(b_i\).

Here is a separating integer function for the wheel. Write \(d_i\) for the marking-coordinate unit vector and \(U_i=d_i+d_{i-1}\). Put \(F(0)=d_0,\ F(z)=-3d_0+2M(z)\) for \(z\ne0\), where \(F(z)=(f_t(z))_t\). Set \(M(e_i)=U_i\); for two nonadjacent support vertices \(i,j\) set \(M=U_i+U_j\). For three consecutive vertices set \(M=U_j\) at the last vertex \(j\) in cyclic order; for three vertices with exactly one adjacent pair set \(M=U_j\) at the isolated vertex \(j\). Set \(M=0\) otherwise. For \(r=4\) each three-vertex path still has a unique last vertex. Write \(q_{i0}=x_i,q_{i1}=y_i\). The \(2\times2\) arrays \(M(q_{i\epsilon}+q_{j\eta})\) for distinct nonadjacent positions and for \(j=i+1\) are, respectively,

\[
 \begin{pmatrix}U_i+U_j&U_i\\U_j&0\end{pmatrix},
 \qquad \begin{pmatrix}0&U_{i+2}\\U_i&U_i+U_{i+2}\end{pmatrix}.
\]
These follow by listing supports. In system \(t\) the first bit \(\epsilon\) is replaced by \(\epsilon_t=\epsilon\mathbin{\rm xor}\mathbf1_{t=i}\). Multiplying \(U_i\) or \(U_{i+1}\) coordinatewise by \(\epsilon_t\) (or its complement) leaves total mass one. Thus the systemwise sum of the appropriate \(M\)-components is one on any single input and two on any distinct pair sum by the arrays; at the same position the sum is \(x_{i+1}\) and again gives two. Consequently the corresponding \(f_t\) totals are \(-1,1\) respectively, and the origin total is one. Every word of length one or two therefore has aggregate observation zero, proving full signed incompatibility.

\paragraph{Six directions.} Use \(D=\{1,\ldots,6\}\subset\F_2^3\) in binary notation (addition is exclusive or), and the three tables

\[
 (1,2,3,5,6,4),\qquad (1,2,3,6,4,5),\qquad(1,2,4,3,5,6).
\]
Tables 1 and 2 share triangle \(123\). Write \(S_0=\sum_{j=1}^6 A_j\). For tables \(1,3\) use \((S_0-A_{13}-A_{14}-A_{26}-A_{45})/2\); for \(2,3\) use \((S_0-A_{12}-A_{15}-A_{36}-A_{45})/2\). Equation~\eqref{eq} verifies both. In point order \(0,\ldots,7\), the rows

\[
 \begin{pmatrix}1&3&3&3&5&5&5&9\\
 0&0&0&0&-4&-4&-4&0\\0&-4&-4&-2&-4&-2&-2&0\end{pmatrix}.
\]
The total is one at zero, \(-1\) at each marked singleton and one at each distinct marked pair sum (sum across corresponding rows, not across a fixed physical column). This separates all words. The matroid is \(M(K_4)\): any four directions span, and the two sides of a \(3+3\) partition cannot both be planes minus zero, as two planes in dimension three intersect. The triangle equations \(1+2=3,\ 1+4=5,\ 2+4=6\) extend each triangle-preserving map linearly on the three-dimensional space of each table. A noninjective such map has kernel \(\{0,7\}\), since no direction maps to zero. Its three image labels would be a triangle common to all markings; the only triangle shared by the first two is \(123\), absent from the third. Thus this is a core. Moreover, on omitting 1 or 2 the two retained binary relation spaces have zero intersection (enumerate the \(2^6\) subsets), despite their common cost-five rule. The singleton coefficient vectors in the last two displayed rules even coincide. Neither a common binary dependency nor an independent singleton marginal need be extractable from each mixed witness.

\paragraph{Four-label cubic identity.} If the sum of directions of labels \(X,Y\) always has label \(A\) or \(B\), the corresponding commuting average projections satisfy
\begin{equation}\label{cubic11}
 I=X+Y+A+B-XA-XB-YA-YB-AB+XAB+YAB.
\end{equation}
Indeed on every character \(p_A,p_B\in\{0,1\}\). If neither is one then the character on the sum is negative, precisely one of \(p_X,p_Y\) equals one; otherwise \(p_A+p_B-p_Ap_B=1\) and the other summand \((p_X+p_Y)(1-p_A)(1-p_B)\) is zero. The polynomial is one. All words are nonempty and the coefficient cost is eleven. This applies to the wheel by taking \(X,Y=a_i,b_i,\ A,B=a_{i+1},b_{i+1}\), and to the six-point family by taking \(1,2,3,4\). The signed certificate excludes depth two.
\subsection{The finite-range two-high-direction graph construction}
For \(r\ge8\) put \(u(m)=\lceil(1+\sqrt{1+8m})/2\rceil\), \(n=\max\{7,1+u(r-2)\}\). Form a Hamilton cycle on \(1,\ldots,n-1\), add chords to make \(r-2\) edges, and add vertex zero and edges \(01,02\), giving a two-connected graph \(B\) with \(r\) edges. There is room for these chords since \(\binom{n-1}2\ge r-2\); also \(n-1\le r-2\). Call an edge far if both ends are at least three. Color the edges in two colors, with \(01,02\) differently colored and at least one far edge of each color (the cycle supplies two). Write \(g(e)\) for the color.

In the space with basis \(a_i=e_i\), take directions \(a_i,b_e=a_i+a_j\) for \(e=ij\), and \(h_0=\sum_i a_i,\ h_1=h_0+a_0\). All are nonzero distinct. Table \(e\) exchanges only \(b_e\) with \(h_{g(e)}\). The low directions have triangles \(\{a_i,a_j,b_e\}\) and the pure edge triangles of \(B\). The low triangle adjacency graph stays connected after deleting any single direction: removing an edge direction keeps its endpoints adjacent in the original triangle, while removing a vertex leaves the underlying graph connected, and every incident edge direction still joins its remaining endpoint. Hence the low matroid is three-connected. Adding a new distinct point in the same span retains this: any cut with both old sides of size at least two inherits the bound, a side with one old point has the other old points spanning everything, and a singleton of a new direction meets the full old span. The only additional physical triangle is \(\{a_0,h_0,h_1\}\), by support cardinalities. It makes the entire triangle graph connected.

Each \(H_e=\{a_i,a_j,b_e\}\) occurs in \(r-1\) tables (all except \(e\)); the pure-edge triangles in \(r-3\) tables. Replacing one member of a low triangle by its high label produces a triangle unique to that table, since the remaining pair determines its physical sum. The extra triangle appears as \(\{a_0,b_e,h_{1-g(e)}\}\), distinct for each table and distinct from these low-triangle replacements by the types of its members. Thus any relation-preserving self-map fixes every \(H_e\) setwise. The graph has minimum degree two, so their intersections fix every vertex label, then each edge label. The extra triangles fix both high labels, since both colors occur. Deleting \(e\) leaves \(H_e\) as a common triangle, of sharp cost five. Also in any fixed edge the two vertex labels always sum to the label \(b_e\) or \(h_{g(e)}\), yielding the four-label cubic formula used for the wheel.

For completeness we give the signed point-function certificate; the high points are not discarded or considered abstract variables. For each nonzero physical point \(z\) and table \(t\), let \([t,z]\) be a formal unit. Its terminal projection is \(\mathbf e_{v_t^{-1}(z)}\) if \(z\in D\), zero otherwise; its pair projection is the indicator of all distinct label pairs summing to \(z\). Write \(U_t(a)=[t,v_t(a)]\). We construct \(W\) with terminal projection the all-ones vector and pair projection zero. If \(W=\sum\lambda_t(z)[t,z]\), take \(f_t(0)=\epsilon_t,\ f_t(z)=\epsilon_t-2\lambda_t(z)\) for \(z\ne0\), where \(\epsilon_t\) indicates one fixed table. These functions have aggregate marked singleton values \(-1\), pair-sum values \(1\), and target \(1\), giving the obstruction.

For color \(g\) choose an opposite-color far edge \(t\), any \(x\ne t\), and put
\[
 L_g=U_t(h_g)-[x,a_0+b_t].
\]
Its terminal projection is the unit on \(h_g\). The first term represents only the pair \(\{a_0,b_t\}\) by the extra triangle; the point \(a_0+b_t\) in the second has just this representation in labels, since its support of size three contains zero and neither endpoint of \(t\) is adjacent to zero. A high/low sum has weight at least \(n-3\ge4\), and a high/high sum is \(a_0\). Thus \(L_g\) has zero pair projection. For each edge \(e\) select a disjoint edge \(s\). Define
\[
 R_{e,s}=U_e(h_{g(e)})-U_s(b_e),\qquad B_e=L_{g(e)}-R_{e,s}.
\]
Both terms in \(R_{e,s}\) refer to physical point \(b_e\). Its representations involve its two vertex directions or two other edge directions of a triangle with it. None uses \(e,s\) (they are disjoint), and no high direction participates; hence the pair projections cancel. It follows that \(B_e\) has terminal projection the unit on \(b_e\) and pair projection zero.

For each edge \(e=ij\) and endpoint \(j\), define \(C_{e,j}\) of terminal projection zero and pair projection the unit on \(\{a_j,b_e\}\). Put \(g=g(e)\).
\begin{itemize}
\item For \(j=0\), take \(U_e(h_{1-g})-L_{1-g}\); the extra triangle gives precisely the desired pair.
\item For \(j\ge3\), take \([e,h_g+a_j]\). Its weight is at least \(n-2\ge5\), and a representation with the other high point would require the nonexistent edge \(0j\). Thus its desired high/low representation is unique.
\item For \(j\in\{1,2\}\), put \(p=0j\). There is just one additional physical representation of \(h_g+a_j\), namely \(h_{1-g}+b_p\). If \(e\ne p\), choose a far edge \(x\) of color \(1-g\) and set \(C_{e,j}=[e,h_g+a_j]-[x,b_p+b_x]\). The latter point has support four containing zero, with unique low representation (no links from zero to far endpoints). Even for \(n=7\) a high/low representation of weight four would be \(h_1\) plus an edge avoiding zero, hence would not contain zero. Larger \(n\) are immediate by weight. Its label pair \(\{b_p,h_{1-g}\}\) cancels the extra representation. If \(e=p\), the extra label pair is \(\{h_0,h_1\}\). Use a color-one far edge \(x\) and subtract \([x,h_0+b_x]\) instead, a weight \(n-2\) point with just the two-high-label representation in table \(x\), as the alternative with the physical \(h_1\) would need the nonexistent three-support direction \(a_0+b_x\).
\end{itemize}
For \(i\ne0\), take a table \(t_i\) not incident to \(i\) and let \(A_i=U_{t_i}(a_i)-\sum_{e=ij}C_{e,j}\). Its pair projection vanishes by the low triangles. For \(i=0\), take any far edge \(t\), the incident edge \(p\) of opposite color, and let
\[
 A_0=U_t(a_0)-\sum_{e=0j}C_{e,j}-[p,b_t+b_p].
\]
The last point has unique representation as proved above and cancels precisely the extra pair \(\{b_t,h_{1-g(t)}\}\). Thus each \(A_i\) has terminal projection the unit on \(a_i\) and pair projection zero. Finally \(W=L_0+L_1+\sum B_e+\sum A_i\) has the required projections. This proves the claimed size \(r+n+2\); for \(8\le r\le56\), \(n\le12\), so the finite-range upper bound used in Section~\ref{sec:scale} follows. Its cubic cost eleven is only an upper bound.

\section{An alternative family with cost-eleven cubic recovery}

Our markings are edges of a bipartite graph rather than vertices of a cycle. Coordinates select the edges, while six independent bits control which pair sums are readable. Keep the two roles separate even when their coordinate sets overlap.

Let \(Q,H\) be binary vector spaces, \(Q^\times=Q\setminus\{0\}\), \(n=|Q^\times|=2^a-1\ge3\). For \(b,c\in Q^\times\) choose \(S_b,T_c\subset H\) of size at least three. In \(Q\oplus H\) put

\[
 S=\bigcup_b\{b\}\times S_b,\quad T=\bigcup_c\{c\}\times T_c,\quad
 K=\bigcup_{b\ne c}\{b+c\}\times(S_b+T_c).
\]
Join \(u\in S\) to \(v\in T\) if \(u+v\in K\); let \(\mathcal E\) be the edge set. Exactly the off-diagonal blocks are complete, since \(K\) omits quotient coordinate zero. Write \(r=|\mathcal E|\) and \(\Delta_S,\Delta_T\) for the two maximum degrees. Assume that every element of \(S_b+T_c\) has at least two representations \emph{within that block pair} for \(b\ne c\), and that

\begin{equation}\label{gap}
 r-\Delta_S-\Delta_T+1>\max(\Delta_S,\Delta_T).
\end{equation}
Let \(x_i,z_i\ (i\in\mathbb Z/3)\) be six independent tag vectors; write \(i^+=i+1,\ i^-=i-1\). Use the fifteen tags

\begin{align*}
 X_i^0&=x_i,&X_i^1&=x_i+z_i+z_{i^+},\\
 Y_i^0&=x_i+z_i,&Y_i^1&=x_i+z_{i^-},&Z_i&=z_i .
\end{align*}
Denote \((X_i^\epsilon,u)\) by \(X_i^\epsilon(u)\), and similarly for \(Y,Z\). Take all \(X_i^\epsilon(S),Y_i^\eta(T),Z_i(K)\) as both directions and default labels, and let \(G\) be their actual binary span. Marker \(p=(u,v)\in\mathcal E\) swaps the two orientations of every \(X_i\) at \(u\) and every \(Y_i\) at \(v\), fixing all other labels. These are distinct bijections. The map \(x_i\mapsto(1,0), z_i\mapsto(1,1)\) assigns three different nonzero types to \(X,Y,Z\). The directions are nonzero and distinct and

\begin{equation}\label{count} N=6(|S|+|T|)+3|K|.\end{equation}
For matched \(i\), the tag sum \(X_i^\epsilon+Y_i^\eta\) is given by

\[
 \begin{array}{c|cc}
 &\eta=0&\eta=1\\\hline
 \epsilon=0&z_i&z_{i^-}\\
 \epsilon=1&z_{i^+}& W=z_0+z_1+z_2
 \end{array}
\]
Here \(W\) is exterior and \emph{the same for all three indices}. Mismatching indices give two \(x\)-bits, never a \(Z\)-tag. By type, every triangle must contain exactly one label of each type, so this table is exhaustive. On omitting \(p=(u,v)\), assign mass \(1/3\) to each of the three pairs \(X_i^0(u),Y_i^0(v)\). Every remaining marking flips neither input or just one; in each case the terminal distribution is uniform on the same three labels \(Z_j(u+v)\). Lemma~\ref{prob} gives the sharp rule.

\subsection{An integer obstruction for signed rules}

We show that the sum of \emph{all} pair weights is an integer linear combination of the exterior rows \(E_tq\). The type-zero rows of any one marking account for all pairs of the same type; their sums are nonzero since the labels are distinct. Each of the other three output types arises from exactly one unordered pair of different input types.

For \(XY\), coordinates \(k\notin K\) are entirely exterior. At \(k\in K\) the pairs with different indices are also exterior and separated by their two \(x\)-bits. For the remaining pairs write \(F_k=\{p=(u,v):u+v=k\}\), a matching. If \(k\) has quotient coordinate \(e\), both projections of \(F_k\) omit block \(e\), since the other input would have quotient coordinate zero. Use \(q_{\epsilon\eta}^p(i)\) for the matched pair weights and abbreviate

\[
 L_0=\sum_{p,i}q_{11}^p(i),\qquad
 (a_p,b_p,c_p)=\sum_i(q_{01}^p(i)-q_{11}^p(i),\
 q_{10}^p(i)-q_{11}^p(i),\ q_{00}^p(i)-q_{11}^p(i)).
\]
At the shared exterior point \((W,k)\), a marking with left input \(u_p\) and right input in block \(e\) gives the row \(L_0+a_p\); it is an actual edge and flips just that left endpoint within \(F_k\). Reversing sides gives \(L_0+b_p\). The marking \(p\) gives \(L_0+c_p\). Take distinct representations \(p,p'\) in the same contributing block pair. The crossed marking \((u_p,v_{p'})\) is present; its row is \(L_0+a_p+b_{p'}\), since two different edges of the matching are affected. Subtract this row from the corresponding left and right rows. The result is \(L_0\) itself, without any need for an entirely unflipped marking. Thus \(4L_0+\sum_p(a_p+b_p+c_p)\), the total matched mass, is an integer combination of actual exterior rows.

For \(XZ\) fix an output coordinate \(v\in T\). The admissible \(X\)-coordinates \(u\) are exactly those outside the quotient block of \(v\). A marking with left input in that omitted block gives a baseline with no \(X\)-flip on this fiber. For each admissible \(u\) there is also a marking flipping just its \(X\)-input in this fiber. The analogous assertion for \(YZ\) fixes \(u\in S\) and toggles one right input. The following table lists, for each internal tag, the orientation/index pairs giving it at baseline and those giving its exterior partner; in each row toggling the input orientation interchanges the two lists.

\[
\begin{array}{c|c|c|c}
 \text{tag}&(\epsilon,j)\ \text{or }(\eta,j)&\text{exterior tag}&
    (\epsilon,j)\ \text{or }(\eta,j)\\\hline
 Y_i^0 &(0,i),(1,i^+) &x_i+z_{i^+}&(0,i^+),(1,i)\\
 Y_i^1 &(0,i^-) &x_i+z_i+z_{i^+}+z_{i^-}&(1,i^-)\\
 X_i^0 &(0,i),(1,i^-) &x_i+z_i+z_{i^-}&(0,i^-),(1,i)\\
 X_i^1 &(0,i^+) &x_i+z_{i^-}+z_{i^+}&(1,i^+)
\end{array}
\]
Different \(i\)'s cannot contaminate these rows because the \(x_i\)-bit is retained. If \(R_0\) is a listed exterior row and \(R_u\) its single-input-flipped version, the internal baseline mass is \(R_0+\sum_u(R_u-R_0)\), component by component. Adding the baseline exterior rows covers all remaining pairs. Outside \(T\), respectively \(S\), all sums of the respective type are exterior. This finishes the row identity

\begin{equation}\label{rowid}
 \sum_{a<b}q_{ab}=\sum_{t,x} C_{t,x}(E_tq)_x,\qquad C_{t,x}\in\mathbb Z .
\end{equation}
It contradicts \eqref{eq} even for signed \(q\). For clarity it also yields a certificate on the original functions. Extend \(C\) by zero elsewhere; fix a marking \(t_0\) and put \(f_t(x)=2C_{t,x}+\mathbf1_{t=t_0}(\mathbf1_{x=0}-\mathbf1_{x\ne0})\). For any compressed coefficients, the difference between the origin coefficient and the sum of the off-origin coefficients at \(t_0\) is \(\sum q\), whereas exterior coefficients are \(-E_tq/2\). Hence \(\sum_t A_w^tf_t=0\) for every original word of length one or two, while \(\sum_t f_t(0)=1\).

\subsection{Connectivity, endomorphisms and recovery}

Fix an off-diagonal quotient block pair, a matched index and one of the three internal orientations. The input pairs run through a complete bipartite graph with sides of size at least three; every edge belongs to the triangle obtained by adjoining its sum. After deleting one input, the remaining inputs are connected by these triangles and every output still occurs, by the two-representation assumption. After deleting one output, at most a matching is removed from the bipartite graph, so it is still connected: vertices on one side have a common neighbor on the other, and no vertex is isolated. Thus the triangles not using the deleted point connect the whole remaining block.

For a fixed \(i\) the \(00\)-blocks connect along common input groups: the quotient bipartite graph is connected since \(n\ge3\). Within each quotient edge, the \(10\)-block attaches to the \(00\)-block at \(i\) through \(Y_i^0\) and to that at \(i^+\) through their common \(Z_{i^+}\) outputs. The \(01\)-block attaches similarly. All these overlaps have size at least three, and all directions occur. Consequently triangle connectivity persists after any single deletion. For a nontrivial partition \(D=A\sqcup B\), a crossing triangle has a minority vector in \(\langle A\rangle\cap\langle B\rangle\). If both parts have size at least two and this intersection has dimension one, every crossing triangle contains the same nonzero vector. Its deletion disconnects the triangle hypergraph, a contradiction. This excludes both one- and two-separations, proving three-connectivity.

For the core it is essential to remember \emph{which} table preserves a triangle. Given a coordinate edge \(p=(u,v)\), the four states, in the order neither, left, right, both, have multiplicities

\[
 r-d(u)-d(v)+1,\qquad d(u)-1,\qquad d(v)-1,\qquad 1 .
\]
They are positive. Any given label triple in any table occurs in exactly one state: the three internal tags have distinct indices, and the fourth is exterior. Call the triangles in the first state high. By \eqref{gap} they occur more often than every non-high triangle. A relation-preserving \(h\) is injective on each triangle and must take a high triangle to another high triangle. If their coordinate pairs are \((u,v)\) and \((u',v')\), then \({\rm star}(u')\cup{\rm star}(v')\subset{\rm star}(u)\cup{\rm star}(v)\). This forces \(u'=u,v'=v\): if \(u'\ne u\), at most one edge at \(u'\) ends at \(v\), and its degree is at least two. The right argument is identical.

Each \(X\)-label occurs in high triangles at two different neighbors; since these triples of type/coordinate positions intersect only at \(X(u)\), its type and coordinate are fixed. The same holds for \(Y\); for \(Z(w)\) use two different representations of \(w\). This does not identify \(X\)- and \(Y\)-positions even when \(u=v\) as numerical coordinates. Fix the input pair \(X_i^\epsilon(u),Y_i^\eta(v)\). In three states it has a marked triangle, so the two image labels have a common local index. Of the four states only the one toggling \((\epsilon,\eta)\) to \((1,1)\) is missing; consequently the image orientations are exactly \(\epsilon,\eta\). Varying the two bits forces a common image index for all four labels at this edge. Connectivity makes it a single map \(i\mapsto\sigma(i)\) for all edges. The \(00\) triangles give \(h(Z_i(w))=Z_{\sigma(i)}(w)\); left-only flips of \(00\) then give \(\sigma(i^+)=\sigma(i)^+\). The only such functions are cyclic rotations. All are bijections. This proves the core property, not pointwise rigidity.

\paragraph{Depth and stability.} Pick any three distinct omissions and take the median of the three corresponding linear rules of cost five. At any actual marking at least two are exact. The median is \(1\)-Lipschitz for the maximum norm on triples, so this blind decoder is \(5\)-Lipschitz on the entire data space. Set \(f(0)=5,\ f(x\ne0)=-3\): the single and repeated readings equal \(1\), the distinct double readings \(-1\). Comparison with zero forces constant at least five for every exact decoder. The antipodal signals \(\pm\varepsilon f\) can both yield measured data zero under \(\ell^\infty\)-noise \(\varepsilon\), proving minimax error \(5\varepsilon\), even for biased estimators. The argument, as distinct from the exhibiting geometries, is the median argument of \cite[Sec.~5]{LL4}.

To see the linear depth exactly, abbreviate the labels at one fixed edge and index by \(A=X_i^0,\ B=X_i^1,\ C=Y_i^0,\ D'=Y_i^1,\ X=Z_i,\ Y=Z_{i^+},\ Z=Z_{i^-}\), at the respective coordinates \(u,v,u+v\). In default physical coordinates \(A,X,Y,Z\) are independent and \(B=A+X+Y,\ C=A+X,\ D'=A+Z\). Write \(P_{UV\cdots}\) for evaluation of the indicated word average and \(I\) for evaluation at zero. Then

\begin{align*}
 I={}&P_A+P_B+(P_C+P_{D'}+P_X+P_Z)/2-P_{AB}\\
 &-(P_{AC}+P_{AD'}+P_{BC}+P_{BD'})/2\\
 &-(P_{AX}+P_{BX}+P_{AZ}+P_{BZ})/2+P_{ABC}+P_{ABD'}.
\end{align*}
For a direct check on a character \(\chi\) of the four-dimensional span, replace each \(P_U\) by \(p_U=(1+\chi(U))/2\) and each word by the product of its factors. Set \(a=p_A,b=p_B,\ c=p_C+p_{D'},\ x=p_X+p_Z\). The right side becomes \(a+b-ab+(1-a-b)x/2+(1-a-b+2ab)c/2\). If \(a\ne b\) it is one. If \(a=b=1\), then \(c=x\); if \(a=b=0\), then \(c=2-x\). This proves the identity on all characters and hence on all functions. The expression is invariant under swapping \(A,B\) or \(C,D'\). Thus every marking has the same rule; the displayed coefficient cost is eleven. Equation~\eqref{rowid} excludes smaller depth but makes no assertion of optimal cubic cost.

For instance let every \(S_b,T_b\) equal the same group \(H\) of order \(s=2^d\ge4\). Then the graph has \(r=n(n-1)s^2\) edges, all sums have \(s\) representations in each block pair, and the degree condition holds because \(n\ge3\). The direction count is \(15ns\). These are independent square-root-scale examples with cost eleven at depth three; the smaller universal size guarantee of Theorem~\ref{main} uses different families and no such cubic cost bound is asserted for all of them.
\section{A rectangle of single swaps cannot be minimal}\label{rectangle}

\begin{proposition}
Let \(\alpha=(a\,b)\), \(\beta=(c\,d)\) be disjoint single transpositions and take the four markings \(v,v\alpha,v\beta,v\alpha\beta\). If any three share a cost-five rule, all four share a cost-five rule.

\end{proposition}
\begin{proof}
Rebase the omitted vertex to \(11\). Use a feasible \(q,z\) for \(00,10,01\). Write \(A,B,C,D'\) for the four actual directions in that order at \(00\). At vertex \(ij\) set \(F_{ij}=\sum_{a'<b'}q_{a'b'}\delta_{v_{ij}(a')+v_{ij}(b')}-\sum_\ell z_\ell\delta_{v_{ij}(\ell)}\). Three of these measures vanish by \eqref{eq}. Terms depending on at most one swap disappear in the mixed difference, leaving

\begin{align*}
 F_{11}-F_{10}-F_{01}+F_{00}
  &=(q_{ac}+q_{bd}-q_{ad}-q_{bc})\\[-2pt]
 &\quad\cdot(\delta_{A+C}-\delta_{B+C}-\delta_{A+D'}+\delta_{B+D'}).
\end{align*}
If the scalar or measure vanishes, the given rule works. Otherwise some cross pair has positive mass. Write the four corners \(X=A+C,Y=B+C,Z=A+D',W=B+D'\). If all are internal, put mass \(1/4\) on each cross pair. Its output multiset is unchanged physically. The multiplicities of \(A,B\) in it are equal: a hit on either occurs precisely from one of \(C,D'\) equal to \(A+B\), producing one of each. Likewise for \(C,D'\). Thus its terminal law is fixed also on labels. If the corners collide then \(A+B=C+D'\), \(X=W,\ Y=Z\); a positive cross pair in the three retained states visits both, forcing both internal.

Otherwise the four corners are distinct. A positive cross pair visits three internal corners; in the only remaining case exactly one corner is exterior. Rename the two swapped pairs internally so that \(W\) is exterior and \(ac\) is the unique possibly positive cross pair. Compare \(F_{10}-F_{00}\) at \(X\). If \(C\ne A+B\) the moving terminal terms at \(A,B\) cannot contribute there. A changing input pair hitting \(X\) has other endpoint \(C\) or \(P=A+B+C\); the former contributes \(-q_{ac}\). Hence \(P\in D\). Similarly \(F_{01}-F_{00}\) at \(X\) forces \(Q=A+C+D'\in D\) if \(A\ne C+D'\). Both exceptions cannot hold as \(B\ne D'\). If only the first holds the second comparison forces \(Q=W\in D\); if only the second holds the first forces \(P=W\in D\). Both contradict exteriority. Thus \(P,Q\) exist outside the four moving labels (coincidence with a moving endpoint would give a zero direction, equal inputs, or the excluded collision).

The labels of \(X,Y,Z\) are fixed: for \(X\) this follows from the excluded exceptions; \(Y=A\) or \(Z=C\) would be such an exception, while \(Y=D'\) or \(Z=B\) would give \(W=C\) or \(W=A\). The other equalities force a zero input. Now \(P,X,Y\) are distinct fixed labels when written by their physical values. Put mass \(1/2\) on each of \(\{P,X\},\{P,Y\}\). Their outputs \(B,A\) have an invariant uniform label law. This proves existence of a rule for all four, not extension of the original \(q\) or compatibility with additional markings. The argument uses single transpositions essentially.

\end{proof}

\end{document}